\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{The Barth--Ionescu conjecture}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={The Barth--Ionescu conjecture on complete intersections},
  pdfkeywords={Complete intersections, normal bundle, Chern roots, relative contact, Schur positivity}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{N}

\newcommand{\ch}{\operatorname{ch}}

\allowdisplaybreaks[2]
\begin{document}
\title{The Barth--Ionescu conjecture on complete intersections}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We present a proof of the Barth--Ionescu conjecture, which asserts that every smooth irreducible nondegenerate complex projective variety of dimension $n$ and degree $d\le n-1$ is a complete intersection, except for the Pl\"ucker Grassmannian $\operatorname{Gr}(2,5)$. Our approach combines an arithmetic rigidity theorem that forces the formal normal degrees to be positive integers with a geometric realization theorem that constructs defining equations from numerical complete intersection data under explicit degree-block inequalities. The argument introduces a finite Hilbert-character method and a relative line-contact technique, and requires no computer enumeration.
\end{abstract}


\section{Introduction}
Hartshorne's conjecture \cite{Hartshorne74}, one of the fundamental
problems in the theory of projective varieties, predicts that a smooth
complex projective variety of dimension $n$ and codimension $c$ is a
complete intersection whenever $n>2c$. A closely related problem is
to determine to what extent the degree of a smooth projective variety
governs its complete-intersection property. More precisely, one asks
how small the degree must be, relative to the dimension, to guarantee
that the variety is a complete intersection.

Hartshorne established the existence of a dimension-dependent degree
bound. The classical result of Barth--Van de Ven, recorded in
\cite{Barth}, gives the bound $\sqrt{2n/5+1/4}+1/2$.
Subsequent developments in vanishing theorems and the geometry of
projective varieties of small degree have provided further insight
into this problem; see, for instance, \cite{BEL,Ionescu08,KwakPark}.
More recently, Park \cite[Theorem 1.2 and Introduction]{Park}
obtained the bound
\[
\min\left\{n-2,\sqrt[3]{\frac{(n+2)^2}{2}}+2\right\},
\]
which is asymptotic to $2^{-1/3}n^{2/3}$.

Motivated by the classification of projective manifolds of small
degree, Ionescu--Russo \cite[Conjecture 3.5]{IR} proposed a
conjecture predicting a sharp linear degree bound, with precisely
one exceptional variety. This conjecture, referred to as the
Barth--Ionescu conjecture by Park, provides a degree-theoretic
counterpart to Hartshorne's conjecture. As observed in
\cite[Corollary 2.9]{Park}, every potential counterexample,
apart from the exceptional Grassmannian, lies in the range
of Hartshorne's conjecture.

The main objective of this paper is to prove this conjecture, yielding the following theorem.

\begin{theorem}
	\label{thm:main}
	Let $X\subset\PP^{n+c}_{\CC}$ be smooth, irreducible and nondegenerate,
	of dimension $n$ and degree $d$. If $d\le n-1$, then $X$ is a
	scheme-theoretic complete intersection, unless it is projectively
	equivalent to the Pl\"ucker embedding
	$\operatorname{Gr}(2,5)\subset\PP^9$.
\end{theorem}

The exceptional Grassmannian has dimension six, codimension three
and degree five, whereas a nondegenerate complete intersection of
codimension three has degree at least eight. Moreover, the degree
bound in Theorem~\ref{thm:main} is optimal: for every $n\ge3$, the
Segre variety
\[
\PP^1\times\PP^{n-1}\subset\PP^{2n-1}
\]
has dimension $n$ and degree $n$, but is not a complete intersection.
Apart from the exceptional Grassmannian, Theorem~\ref{thm:main}
implies that
\[
c\le\lfloor\log_2 d\rfloor.
\]
In particular, apart from the exceptional Grassmannian,
a variety of prime degree in the stated range must be
a hypersurface.

Our approach separates the complete-intersection problem into two
fundamental questions. The first is whether the Chern classes of the
normal bundle necessarily coincide with those of a complete
intersection. The second is whether such numerical information is
sufficient to recover the defining equations of the variety.
This distinction is essential: numerical agreement with a complete
intersection does not, by itself, imply the existence of defining
equations of the prescribed degrees.

Let $H=c_1(\OO_X(1))$ and $N_X=N_{X/\PP^{n+c}}$.
We say that $X$ is a \emph{numerical complete intersection} of type
$(b_1,\ldots,b_c)$ if
\[
c(N_X)=\prod_{i=1}^c(1+b_iH),\qquad
d=\prod_{i=1}^c b_i,\qquad
b_i\in\ZZ_{\ge2},
\]
where the Chern classes are taken in rational cohomology.
Throughout the paper, we abbreviate complete intersection as CI.

Our first main contribution is a numerical rigidity theorem.
Using the known classification results for varieties of small
degree, we reduce the Barth--Ionescu conjecture to the numerical
range considered in the following theorem
(see Lemma~\ref{lem:reduce}).

\begin{theorem}
	\label{prop:small}
	Let $X\subset\PP^{n+c}_{\CC}$ be smooth, irreducible and nondegenerate
	of dimension $n$ and degree $d$. Suppose that
	\[
	c\ge3,\qquad 3c+2\le d\le n-1,\qquad c^2\le2(d-2).
	\]
	Then $X$ is a numerical complete intersection.
\end{theorem}

The significance of this result is that the geometry and the
small-degree hypothesis force the formal normal degrees to be
positive integers. It therefore reduces the original geometric
problem to the realization of a numerical complete intersection.

Our second main contribution is a general realization theorem,
which is independent of the small-degree hypothesis and is of
interest beyond the Barth--Ionescu conjecture.

\begin{theorem}
	\label{thm:full-extraction54}
	Let $X\subset\PP^{n+c}_{\CC}$ be a smooth irreducible nondegenerate
	numerical CI of type $2\leq b_1\leq\cdots\leq b_c$, with
	$n\geq c+2$ and $c\geq2$. Write
	\[
	a_1=\sum_{i=1}^c(b_i-1),\qquad i_X=n+1-a_1,
	\]
	and let $q_{\max}$ be the largest multiplicity of a degree among
	the $b_i$. Suppose that for every start $k+1$ of a distinct degree
	block ($k=0$, or $b_k<b_{k+1}$, with $k<c$),
	\begin{equation}\label{eq:suffix54}
		\sum_{i=1}^k(b_i-1)+(c-k)b_{k+1}\leq n+1.
	\end{equation}
	Then $X$ is a scheme-theoretic CI of its numerical type.
	The conditions hold in particular if
	\begin{equation}\label{eq:multiplicity54}
		i_X\ge q_{\max}.
	\end{equation}
	Thus they hold if
	\begin{equation}\label{eq:sum54}
		\sum_{i=1}^c b_i\leq n+1,
	\end{equation}
	which is equivalent to $i_X\ge c$; they also hold for every Fano
	numerical type whose degrees are pairwise distinct.
	The block inequalities themselves imply that $X$ is Fano.
	No bound on $d$, on the individual $b_i$, or on the number of
	distinct degrees is separately imposed in this theorem.
\end{theorem}

Theorem~\ref{thm:full-extraction54} gives a criterion for passing
from numerical Chern data to a scheme-theoretic complete
intersection. In codimension two, Ran \cite{Ran} established
the complete-intersection property for numerical types $(a,b)$
in $\PP^N$ with $a\le b$ and $a\le N-2$.
The stronger bound $a\le N-1$ is recorded by Ellia--Franco
\cite[Corollary 2.3 and Remark 2.4 in the preprint]{EF},
who attribute it to Holme--Schneider \cite{HolmeSchneider}.
These results already cover the codimension-two specialization
of our realization theorem.

In contrast to criteria that require an actual quotient of a
direct sum of positive line bundles onto the normal bundle,
such as Faltings's criterion \cite{Faltings,Badescu}, our
theorem requires only numerical Chern data and explicit
inequalities involving the prescribed degrees. In particular,
it applies in arbitrary codimension within the stated
dimension range.

Theorems~\ref{prop:small} and \ref{thm:full-extraction54}, together
with the geometric reduction, yield Theorem~\ref{thm:main}.
Indeed, for the numerical type obtained in Theorem~\ref{prop:small},
we have
\[
\sum_{i=1}^c b_i\leq\prod_{i=1}^c b_i=d\leq n-1,
\]
so the hypotheses of the realization theorem are automatically
satisfied.

The proof combines methods from algebraic geometry, topological
$K$-theory and arithmetic. For numerical rigidity, we develop a
finite Hilbert-character identity derived from Riemann--Roch,
together with integral binomial traces and prime-local divisibility
conditions. These tools provide complementary criteria for forcing
the integrality of the formal normal degrees and extend the use
of arithmetic restrictions on Chern roots developed in
\cite{HolmeSchneider,EF,DCR}.

A further ingredient is a quadratic rigidity result
(Corollary~\ref{cor:quad130}), established independently using
Zak's theorem on tangencies. For varieties defined by quadrics,
Ionescu--Russo \cite{IR} proved the Hartshorne conjecture in the
range $n\ge2c+1$ and classified the boundary case $n=2c$,
while Watanabe \cite{Watanabe} classified the case $n=2c-1$.
Our quadratic rigidity result concerns the space of quadrics
containing $X$, without assuming that they define $X$.

The combination of these geometric and arithmetic constraints
settles the remaining numerical cases without computer enumeration.

For the geometric realization theorem, we develop a relative
line-contact method inspired by Ran's secant-line approach
\cite{Ran}. The method establishes the simultaneous conormal
independence of equations of the first possible degree and
constructs the defining equations successively in degree blocks.
In particular, it provides a way to pass directly from numerical
normal Chern data to the complete-intersection property, without
assuming a splitting of the normal bundle.

The paper is organized as follows. Section~2 establishes the
geometric reduction and the basic properties of the normal Chern
data. Section~3 develops the relative line-contact method and
proves the realization theorem and quadratic rigidity.
Sections~4 and~5 establish the global and prime-local arithmetic
criteria, respectively. Section~6 completes the proof of numerical
rigidity, and Section~7 combines these results to prove the main
theorem.

\section{Reduction and normal Chern data}\label{sec:reduction}
Write $N=n+c$, $H=c_1(\OO_X(1))$, $d=\int_X H^n$, $i:X\hookrightarrow\PP^N$, $N_X=N_{X/\PP^N}$, and $S=\CC[x_0,\ldots,x_N]$. Throughout, intersection degrees are computed in rational cohomology unless an integral lattice is explicitly mentioned.
\begin{lemma}\label{lem:reduce}
A counterexample to Theorem~\ref{thm:main}, other than the indicated Grassmannian, must satisfy
\begin{equation}\label{eq:reduce}
 c\ge3,\quad 3c+2\le d\le n-1,\quad n\ge3c+3,\quad c^2\le2(d-2).
\end{equation}
It is Fano and $\operatorname{Pic}(X)=\ZZ[\OO_X(1)]$.
\end{lemma}
\begin{proof}
The cases $c=0$ and $c=1$ are immediate. If $c=2$, then
$d\ge c+1$ and $d\le n-1$ imply $n\ge4$. Since $d\le2n+2$,
the complete-intersection property follows from
\cite[Corollary 3.5]{Park}.

We may therefore assume that $c\ge3$. The nondegeneracy of $X$
gives $d\ge c+1$, and hence $c\le n-2$. We now apply the
classification results of \cite[Proposition 2.8]{Park}
successively. Part (1) excludes $d\le c+2$, apart from the
indicated Grassmannian and its hyperplane section; the latter
has $d=n=5$ and thus does not satisfy $d\le n-1$.
Part (2) then gives $d\ge2c+2$. Since every non-CI variety
listed there with degree $2c+2$ satisfies $d\ge n$, we obtain
$d\ge2c+3$. Finally, Part (3) yields $d\ge3c+2$, with the
only additional exception being an isomorphic projection of
the Grassmannian of lines in $\PP^5$. This variety has
dimension eight and degree fourteen, so it is again excluded
by our degree hypothesis.

Consequently,
\[
n\ge d+1\ge3c+3.
\]
In particular, $n\ge2c+1$, and
\cite[Lemma 2.10]{Park} gives
\[
c^2\le2(d-2).
\]
Moreover, since $d<nc+2$ and $c\le n-2$, it follows from
\cite[Theorem 2.4]{Park} that $X$ is Fano. The Barth--Larsen
theorem \cite{BarthLarsen,Larsen}, applicable whenever
$n\ge c+2$ (see \cite[Theorem 2.1]{Park}), further gives
\[
\operatorname{Pic}(X)=\ZZ[\OO_X(1)].
\]

Finally, the numerical hypotheses of Theorem~\ref{prop:small}
also imply $n\ge3c+3$, $d<nc+2$ and $c\le n-2$. Hence the
same arguments establish the Fano and Picard group assertions
in that setting.
\end{proof}
The arithmetic argument uses integral scalar normal Chern classes. The top class is supplied directly by self-intersection, so the needed dimension range is slightly wider than the range obtained by applying Barth--Larsen in every Chern degree.

\begin{lemma}\label{lem:scalar140}
Let $X\subset\PP^{n+c}_{\CC}$ be smooth, irreducible and nondegenerate, with $c\ge2$ and $n\ge3c-2$. Every Chern class of $N_X$ and of $E=N_X(-1)$ is an integral scalar class. In particular, write
\begin{equation}\label{eq:chern}
 c_j(E)=a_jH^j,\qquad a_j\in\ZZ,\quad a_0=1,\qquad P(t)=\sum_{j=0}^c a_jt^j.
\end{equation}
Then
\begin{equation}\label{eq:degree}P(1)=d,\end{equation}
all $a_j$ are nonnegative, and $a_c>0$. Moreover $\operatorname{Pic}(X)=\ZZ[\OO_X(1)]$ and $K_X=\OO_X(a_1-n-1)$.
\end{lemma}
\begin{proof}
We first establish the integrality of the scalar Chern classes.
For $0\le j<c$, the integral Barth--Larsen theorem
\cite{BarthLarsen,Larsen}, in the form of
\cite[Theorem 2.1]{Park}, gives
$c_j(N_X)=\nu_jH^j$ with $\nu_j\in\ZZ$, since
\[
2j\le2c-2\le n-c.
\]
The top Chern class is obtained instead from the self-intersection
formula:
\[
c_c(N_X)=i^*i_*1=dH^c
\quad\text{in }H^{2c}(X,\ZZ).
\]
In particular, we do not need $H^{2c}(X,\ZZ)$ to be generated
by $H^c$. The integral twisting formulas applied to
$E=N_X(-1)$ now give \eqref{eq:chern}. Comparing the top Chern
classes in $N_X=E(1)$ and using $H^c\ne0$, we obtain
\eqref{eq:degree}.

We next establish the positivity properties of the coefficients
$a_j$. The Euler and normal sequences yield a surjection
\[
\OO_X^{N+1}\twoheadrightarrow E.
\]
Thus $E$ is globally generated, and the nonnegativity of its
Chern coefficients follows from standard Chern class positivity.
To prove the strict inequality $a_c>0$, we show that a general
section arising from the above surjection has a nonempty
regular zero scheme.

Consider the tangent incidence variety
\[
\mathcal T=\{(x,p)\in X\times\PP^N:p\in T_xX\},
\]
where $T_xX$ denotes the embedded projective tangent space.
The first projection makes $\mathcal T$ a $\PP^n$-bundle over
$X$, so $\dim\mathcal T=2n$. Let $T$ be the image of the second
projection. Suppose that $T\ne\PP^N$. For a general smooth
point $p\in T$, the corresponding fibre has dimension
\[
2n-\dim T\ge n-c+1.
\]
For every $x$ in this fibre, the linear space $T_xX$ is
contained in $T$ and passes through $p$. Hence
$T_xX\subset T_pT$. Any hyperplane containing $T_pT$ is
therefore tangent to $X$ along a locus of dimension at least
$n-c+1$. Since $n\ge3c-2$ and $c\ge2$, we have
$n-c+1>c-1$, contradicting Zak's theorem on tangencies
\cite[Chapter I, Corollary 1.8]{Zak}, which bounds the
dimension of a hyperplane contact locus by $c-1$.
Consequently, $T=\PP^N$.

The section of $E$ induced by a vector representing
$p\in\PP^N$ vanishes precisely at the points $x\in X$
such that $p\in T_xX$. The equality $T=\PP^N$ therefore
ensures that every such section has a nonempty zero scheme.
Moreover, the universal zero incidence is a vector bundle
over $X$. By generic smoothness, a general section from this
generating space has a regular zero scheme of codimension $c$.
Its degree is positive, and hence
\[
0<\int_X c_c(E)H^{n-c}
=a_c\int_X H^n=a_cd.
\]
It follows that $a_c>0$.

Finally, since $n-c\ge2$, the Barth--Larsen theorem gives
\[
H^1(X,\ZZ)=0,\qquad H^2(X,\ZZ)=\ZZ H.
\]
Hodge decomposition and the exponential sequence then imply
$\operatorname{Pic}(X)=\ZZ[\OO_X(1)]$.
Since $c_1(N_X)=(a_1+c)H$, the adjunction formula gives
\[
K_X=\OO_X(a_1-n-1),
\]
as required.
\end{proof}

In the remainder of this section assume $c\ge2$ and $n\ge3c-2$, and use the notation of Lemma~\ref{lem:scalar140}.

\begin{lemma}\label{lem:pf}
All $a_j$ for $0\le j\le c$ are positive integers, and
\[
 a_j^2\ge a_{j-1}a_{j+1}\qquad(1\le j<c).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:scalar140}, all the coefficients $a_j$ are
nonnegative integers, with $a_0=1$ and $a_c>0$. We use Schur
positivity for the globally generated bundle $E$: every Schur
class of weighted degree $M\le n$ has nonnegative degree after
intersection with $H^{n-M}$; see \cite{Fulton,FL}.

We first prove log-concavity. For $1\le j<c$, the dual
Jacobi--Trudi formula \cite{Macdonald}, applied to the partition
with conjugate $(j,j)$, gives the Schur class
\[
c_j(E)^2-c_{j-1}(E)c_{j+1}(E).
\]
Since its weighted degree is $2j\le n$, Schur positivity gives
\[
0\le\int_X
\bigl(c_j(E)^2-c_{j-1}(E)c_{j+1}(E)\bigr)H^{n-2j}
=d(a_j^2-a_{j-1}a_{j+1}).
\]
As $d>0$, we obtain the desired inequalities
\[
a_j^2\ge a_{j-1}a_{j+1}\qquad(1\le j<c).
\]

It remains to prove strict positivity. Fix $1\le j<c$ and put
$q=\min\{j,c-j\}$. For $1\le l\le q$, the Schur class
associated with the conjugate partition $(c-l,l)$ is
\[
c_{c-l}(E)c_l(E)-c_{c-l+1}(E)c_{l-1}(E).
\]
Its weighted degree is $c\le n$, so Schur positivity yields
\[
a_{c-l}a_l\ge a_{c-l+1}a_{l-1}.
\]
Iterating these inequalities, we obtain
\[
a_ja_{c-j}=a_qa_{c-q}
\ge a_{q-1}a_{c-q+1}
\ge\cdots\ge a_0a_c=a_c>0.
\]
Since all the coefficients are nonnegative, it follows that
$a_j>0$ for every $0\le j\le c$.

Thus both strict positivity and log-concavity follow from
ordinary Schur positivity for two-column partitions, without
requiring any higher-order Toeplitz positivity theorem.
\end{proof}

Write
\[
 P(t)=\prod_{i=1}^c(1+\alpha_i t),\quad R(z)=\prod_i(z-\alpha_i)\in\ZZ[z],\quad b_i=1+\alpha_i,\quad w=\sum_i b_i=c+a_1.
\]
These are formal scalar roots; no splitting of $E$ is assumed. The normal Chern polynomial is $\prod_i(1+b_it)$ and $\prod_i b_i=d$. In particular $b_i\ne0$. Adjunction and $\operatorname{Pic}(X)=\ZZ[\OO_X(1)]$ give $K_X=\OO_X(a_1-n-1)$. When $X$ is Fano, its index is thus $i_X=n+1-a_1$.
\begin{lemma}\label{lem:index}
In the range \eqref{eq:reduce}, write $i_X=n+1-a_1$ for the Fano index with respect to $H$. Then
\begin{equation}\label{eq:genus} a_1\le\left\lceil\frac{d-1}{c}\right\rceil,\qquad i_X\ge (1-1/c)d+1.\end{equation}
\end{lemma}
\begin{proof}
Let $C\subset\PP^{c+1}$ be a general curve section of $X$.
Then $C$ is smooth, integral and nondegenerate, with
$\deg C=d$. By adjunction,
\[
K_C=\OO_C(a_1-2),
\qquad 2g(C)-2=(a_1-2)d.
\]
Write $d-1=cm+u$, where $0\le u<c$. Castelnuovo's genus
bound (see also \cite[proof of Lemma 2.5]{Park}) yields
\[
(a_1-2)d+2=2g(C)\le cm(m-1)+2mu.
\]

We claim that $a_1\le\lceil(d-1)/c\rceil$.
If $u=0$, then $d=cm+1$. Assuming $a_1\ge m+1$ gives
\[
(a_1-2)d+2
\ge(m-1)(cm+1)+2
>cm(m-1),
\]
a contradiction. If $u>0$, then $d=cm+u+1$.
Assuming $a_1\ge m+2$ gives
\[
\begin{aligned}
	(a_1-2)d+2-\bigl(cm(m-1)+2mu\bigr)
	&\ge m(c+1-u)+2\\
	&>0,
\end{aligned}
\]
again a contradiction. Thus $a_1\le m$ when $u=0$ and
$a_1\le m+1$ when $u>0$. In either case,
\[
a_1\le\left\lceil\frac{d-1}{c}\right\rceil.
\]

Finally, using $n\ge d+1$, we obtain
\[
\begin{aligned}
	i_X=n+1-a_1
	&\ge d+2-\left\lceil\frac{d-1}{c}\right\rceil\\
	&\ge d+2-\left(\frac{d-1}{c}+1\right)\\
	&\ge\left(1-\frac1c\right)d+1.
\end{aligned}
\]
This proves both assertions.
\end{proof}
\subsection*{A bound on the roots}\label{sec:sector}
Set $s=a_1\ge1$. Log-concavity implies $a_j/a_{j-1}\le s$. The Enestr\"om--Kakeya bound therefore gives
\begin{equation}\label{eq:origin-disk}
 |\alpha_i|\le s\quad(1\le i\le c).
\end{equation}
For completeness, the coefficients of $z^c+(a_1/s)z^{c-1}+\cdots+a_c/s^c$ are nondecreasing in ascending degree. If $Q(z)$ is this polynomial, then $(1-z)Q(z)$ has leading term $-z^{c+1}$ and the remaining coefficients are nonnegative with sum one. For $|z|>1$ the leading term dominates, so all roots $-\alpha_i/s$ have modulus at most one.

We will also use the elementary consequence of positive log-concavity
\begin{equation}\label{eq:interp119}
 a_j\ge a_c^{j/c},\qquad a_j\ge a_1^{(c-j)/(c-1)}a_c^{(j-1)/(c-1)}\quad(1\le j\le c).
\end{equation}
Indeed the polygonal interpolation of the logarithms of the positive coefficients is concave.

\section{From numerical degrees to equations}\label{sec:geometry}

In this section, we establish the geometric realization theorem
independently of the arithmetic splitting results. Our aim is to
recover the defining equations of a variety from its normal Chern
data.

The main idea is to construct lines with prescribed contact length
with $X$ inside a containing complete intersection $Y$. The number
of conditions needed to ensure that a line lies in $Y$ is controlled
by the sum of the degrees of its defining equations, rather than
their product. Each subsequent increase in the contact length is
governed by the relative normal bundle $\NN_{X/Y}$.

The use of multiple contact of lines to study containing
hypersurfaces goes back to Ran \cite{Ran}; see also
\cite[Introduction]{EF} for applications in codimension two.
We develop a relative version of this method that allows the
contact points to lie in a prescribed integral subvariety and
permits the containing complete intersection to be singular away
from $X$. This additional flexibility will be essential for
establishing the simultaneous conormal independence of defining
equations.

We begin with a basic observation concerning zero schemes of
sections of vector bundles.

\smallskip
\noindent\emph{A zero-locus observation.}
Let $T$ be an integral projective variety of dimension $u$,
with hyperplane class $H$, and let $F$ be a vector bundle of
rank $1\le e\le u$. Suppose that
$c_e(F)=\lambda H^e$ in rational cohomology, with $\lambda\ne0$.
Then every section of $F$ has a nonempty zero scheme.
Indeed, a nowhere vanishing section would give a locally free
quotient of $F$ by $\OO_T$ of rank $e-1$, forcing $c_e(F)=0$,
contrary to
\[
\int_{[T]}c_e(F)H^{u-e}
=\lambda\deg_H T\ne0.
\]
Moreover, by the height theorem, every irreducible component
of the zero scheme has dimension at least $u-e$.
This observation remains valid when $T$ is singular.
For $e=0$, the zero scheme of the unique section is simply $T$.

\smallskip
\noindent\emph{Families of lines through a fixed point.}
Fix a closed point $p\in\PP^N$ and a representative
$\widetilde p\in\CC^{N+1}$. For a closed subscheme
$T\subset\PP^N$ not containing $p$, the tautological line
bundle and the fixed line $\CC\widetilde p$ define a subbundle
\[
\OO_T(-1)\oplus\OO_T\subset\OO_T^{N+1}.
\]
Its projectivization of lines $\mathcal P_T\to T$ comes with
a natural morphism
$\varphi_T:\mathcal P_T\to\PP^N$, whose fibre over a closed
point $x\in T$ maps isomorphically onto the line
$\langle p,x\rangle$. Let $\sigma_T$ be the distinguished
section corresponding to $x$, and let $J_T$ denote its ideal.

Locally, near $\sigma_T$, a point on the line is represented
by $[v+u\widetilde p]$, where $v$ is a local generator of
$\OO_T(-1)$. Replacing $v$ by $\lambda v$ replaces $u$ by
$\lambda u$. Thus this affine chart is the total space of
$\OO_T(1)$, with $\sigma_T$ as its zero section. Consequently,
\[
J_T^j/J_T^{j+1}\simeq\sigma_{T*}\OO_T(-j).
\]
For $j\ge1$, let $D_j(T)\subset\mathcal P_T$ be the closed
subscheme defined by $J_T^j$. Locally, its algebra over $T$
is $\OO_T[u]/(u^j)$. In particular, $D_j(T)$ is finite locally
free of degree $j$ over $T$ and represents the length-$j$
infinitesimal neighborhood of the distinguished point on
each line. All these constructions are compatible with
restriction to closed subschemes of $T$.

Our first lemma controls the dimension loss incurred by
requiring the lines through $p$ to lie in a prescribed
complete intersection.

\begin{lemma}
	\label{lem:lines-in-ci54}
	Let $Y\subset\PP^N$ be a complete intersection defined by
	homogeneous forms $A_1,\ldots,A_k$ of degrees
	$a_1,\ldots,a_k$, and put
	\[
	L=\sum_{i=1}^k(a_i-1).
	\]
	Let $W\subset Y$ be an integral closed subvariety of
	dimension $m\ge L$, and let $p\in Y\setminus W$ be a closed
	point. Then there exists an integral closed subvariety
	$T_0\subset W$ with
	\[
	\dim T_0\ge m-L
	\]
	such that the morphism $\varphi_{T_0}:\mathcal P_{T_0}\to\PP^N$
	factors scheme-theoretically through $Y$. In particular,
	$\langle p,x\rangle\subset Y$ for every closed point
	$x\in T_0$.
\end{lemma}

\begin{proof}
	The condition that $\langle p,x\rangle$ is contained in $Y$
	is equivalent to the vanishing of all coefficients of
	\[
	A_i(v+t\widetilde p),\qquad 1\le i\le k.
	\]
	Since both $x$ and $p$ belong to $Y$, the constant and leading
	coefficients already vanish. For each $i$, the remaining
	coefficients, indexed by $1\le j<a_i$, define sections of
	$\OO_W(a_i-j)$.
	
	Thus the condition that the entire line lies in $Y$ is
	expressed by the vanishing of a section of the rank-$L$
	bundle
	\[
	\mathcal E_0=
	\bigoplus_{i=1}^k\bigoplus_{j=1}^{a_i-1}
	\OO_W(a_i-j).
	\]
	Its top Chern class is
	\[
	c_L(\mathcal E_0)
	=\left(\prod_{i=1}^k(a_i-1)!\right)H^L.
	\]
	Since $m\ge L$, the zero-locus observation gives a reduced
	irreducible component $T_0$ of the zero scheme with
	$\dim T_0\ge m-L$. If $L=0$, we simply take $T_0=W$.
	
	Over $T_0$, all coefficients of the restrictions of the
	defining equations $A_i$ vanish as sections. Therefore
	the morphism $\varphi_{T_0}:\mathcal P_{T_0}\to\PP^N$
	factors scheme-theoretically through $Y$.
\end{proof}

Having constructed a family of lines contained in $Y$,
we next study how their contact length with $X$ can be
increased. The following lemma identifies the obstruction
to increasing the contact length by one with a section
of a suitable twist of the relative normal bundle.

\begin{lemma}
	\label{lem:contact-extension54}
	Let $X\subset Y\subset\PP^N$, where $X$ is a smooth
	irreducible projective variety and $Y$ is smooth along $X$.
	Put
	\[
	r=\operatorname{codim}_Y X\ge1,\qquad E=\NN_{X/Y}.
	\]
	Let $T\subset X$ be an integral closed subvariety, and fix
	a closed point $p\in Y\setminus X$. Suppose that the natural
	morphism $\varphi_T:\mathcal P_T\to\PP^N$ factors through a
	morphism $f_T:\mathcal P_T\to Y$.
	
	Let $j\ge1$ be an integer, and assume that
	$f_T|_{D_j(T)}$ factors through $X$. Then there is a section
	\[
	\omega_j\in H^0(T,E(-j)|_T)
	\]
	such that, for every closed subscheme $T'\subset T$, the
	morphism $D_{j+1}(T')\to Y$ factors through $X$ if and only
	if $\omega_j|_{T'}=0$.
	
	In particular, if $\dim T\ge r$ and
	\[
	c_r(E(-j)|_T)=\lambda H^r,\qquad \lambda\ne0,
	\]
	then there exists an integral closed subvariety
	$T'\subset T$ with
	\[
	\dim T'\ge\dim T-r
	\]
	such that $D_{j+1}(T')\to Y$ factors through $X$.
\end{lemma}

\begin{proof}
	Since $D_j(T)\to Y$ factors through $X$, the pullback of
	the ideal $\mathcal I_{X/Y}$ to $D_{j+1}(T)$ takes values
	in
	\[
	J_T^j/J_T^{j+1}\simeq\sigma_{T*}\OO_T(-j).
	\]
	This ideal is square-zero, since $2j\ge j+1$, and is
	annihilated by $J_T$. Consequently, the pullback kills
	$\mathcal I_{X/Y}^2$, and the induced module structure
	on the target factors through the distinguished section.
	We therefore obtain an $\OO_T$-linear morphism
	\[
	\left.(\mathcal I_{X/Y}/\mathcal I_{X/Y}^2)\right|_T
	\longrightarrow\OO_T(-j).
	\]
	Since $X$ is smooth and $Y$ is smooth along $X$, the
	immersion $X\hookrightarrow Y$ is regular, with conormal
	bundle $E^*$. The displayed morphism thus corresponds
	to a section
	\[
	\omega_j\in H^0(T,E(-j)|_T).
	\]
	
	The geometric meaning of $\omega_j$ can be seen directly
	in local coordinates. The algebra of $D_{j+1}(T)$ is locally
	$\OO_T[u]/(u^{j+1})$, and the section $\omega_j$ records
	the coefficient of $u^j$ in the pullbacks of the local
	equations of $X$. All lower-order coefficients already
	vanish by hypothesis. Hence $\omega_j$ measures precisely
	the obstruction to increasing the contact length from
	$j$ to $j+1$.
	
	Since the construction is compatible with restriction to
	closed subschemes, the morphism $D_{j+1}(T')\to Y$ factors
	through $X$ if and only if $\omega_j|_{T'}=0$.
	
	Under the additional dimension and top Chern class
	hypotheses, the zero-locus observation guarantees that
	$\omega_j$ has a nonempty zero scheme. Taking a reduced
	irreducible component $T'$ of this zero scheme, we obtain
	\[
	\dim T'\ge\dim T-r,
	\]
	and the required factorization through $X$ follows.
\end{proof}

Combining the preceding two lemmas, we obtain the relative
contact result needed for the geometric realization theorem.
The dimension budget has two contributions: $L$ conditions
ensure that the lines lie in $Y$, and at most $r$ further
conditions are required for each successive increase in
the contact length with $X$.

\begin{lemma}
	\label{lem:relative-contact54}
	Let $X\subset\PP^N$ be a smooth irreducible projective
	variety of dimension $n$, and let $Y$ be a complete
	intersection of $k$ homogeneous forms $A_i$ of degrees
	$a_i$, containing $X$ and smooth along $X$. The case $k=0$ means $Y=\PP^N$. Put
	\[
	r=\operatorname{codim}_Y X\ge1,\qquad
	E=\NN_{X/Y},\qquad
	L=\sum_{i=1}^k(a_i-1).
	\]
	Let $s\ge0$ be an integer. Suppose that, in rational cohomology,
	\[
	c_r(E(-j))=\lambda_jH^r,\qquad
	\lambda_j\ne0\qquad(1\le j\le s),
	\]
	where $H=c_1(\OO_X(1))$.
	
	Let $W\subset X$ be a nonempty closed irreducible reduced
	subvariety of dimension
	\[
	m\ge L+rs.
	\]
	Then for every closed point $p\in Y\setminus X$ there exists
	a closed point $x\in W$ such that the line
	$\ell=\langle p,x\rangle$ is contained in $Y$ and the
	length-$(s+1)$ infinitesimal subscheme of $\ell$ supported
	at $x$ is contained in $X$.
\end{lemma}

\begin{proof}
	By Lemma~\ref{lem:lines-in-ci54}, there exists an integral
	closed subvariety $T_0\subset W$ with
	\[
	\dim T_0\ge m-L
	\]
	such that the family of lines over $T_0$ factors
	scheme-theoretically through $Y$. Its distinguished section
	$D_1(T_0)$ already maps into $X$.
	
	We now apply Lemma~\ref{lem:contact-extension54} successively
	to construct integral closed subvarieties
	\[
	T_0\supset T_1\supset\cdots\supset T_s
	\]
	such that
	\[
	\dim T_j\ge m-L-rj
	\]
	and $D_{j+1}(T_j)\to Y$ factors through $X$.
	
	Suppose that $T_{j-1}$ has been constructed, where
	$1\le j\le s$. By the dimension hypothesis,
	\[
	\dim T_{j-1}\ge m-L-r(j-1)\ge r.
	\]
	Moreover, restricting the assumed Chern class identity
	to $T_{j-1}$ gives
	\[
	c_r(E(-j)|_{T_{j-1}})=\lambda_jH^r,
	\qquad\lambda_j\ne0.
	\]
	Lemma~\ref{lem:contact-extension54} therefore produces
	an integral closed subvariety $T_j\subset T_{j-1}$ with
	\[
	\dim T_j\ge\dim T_{j-1}-r\ge m-L-rj,
	\]
	over which the contact length is at least $j+1$.
	This completes the induction.
	
	Finally, since $T_s$ is nonempty and
	$\dim T_s\ge m-L-rs\ge0$, we may choose a closed point
	$x\in T_s$. By construction, the line $\ell=\langle p,x\rangle$
	is contained in $Y$, and its length-$(s+1)$ infinitesimal
	subscheme supported at $x$ is contained in $X$.
\end{proof}

We emphasize that Lemma~\ref{lem:relative-contact54}
requires neither smoothness nor expected-dimensionality
of the intermediate parameter spaces. Furthermore,
$Y$ is required to be smooth only along $X$, and the
prescribed point $p$ need not be a smooth point of $Y$.
These features will allow us to apply the lemma to the
intermediate complete intersections arising in the
successive construction of defining equations.

\begin{proposition}
	\label{prop:relative-first54}
	Retain the geometric setup of
	Lemma~\ref{lem:relative-contact54}, and assume that $Y$ is
	integral. Fix an integer $b\ge2$ and suppose that
	$c_r(E(-j))$ is a nonzero scalar multiple of $H^r$ for
	every $1\le j<b$. Then the following statements hold.
	
	\begin{enumerate}
		\item If $L+r(b-1)\le n$, then
		\[
		(I_X)_e=(I_Y)_e\qquad(1\le e<b).
		\]
		
		\item Suppose that either
		\begin{equation}\label{eq:strict-budget123}
			L+rb\le n,
		\end{equation}
		or
		\[
		L+rb=n+1\qquad\text{and}\qquad c_r(E^*(b))=0.
		\]
		Then, writing $V_b=(I_X)_b/(I_Y)_b$, the conormal evaluation
		\[
		V_b\otimes\OO_X\longrightarrow E^*(b)
		\]
		is a subbundle inclusion. In particular, every nonzero
		relative equation of degree $b$ defines a hypersurface
		in $Y$ that is nonsingular along $X$.
		
		\item Under the hypotheses of {\rm(2)}, if $E$ has scalar
		Chern polynomial
		\[
		\prod_{i=1}^r(1+\gamma_i t),
		\]
		then $\dim V_b$ is at most the multiplicity of $b$ among
		the formal normal degrees $\gamma_1,\ldots,\gamma_r$,
		without any integrality assumption on these degrees.
	\end{enumerate}
\end{proposition}

\begin{proof}
	The underlying idea is that a degree-$e$ equation cannot
	have more than $e$ zeros on a line unless it vanishes
	identically. For conormal independence, the vanishing
	of the conormal section supplies one additional order
	of vanishing.
	
	\smallskip
	\noindent\emph{(1) Absence of lower-degree relative equations.}
	Suppose that $G$ represents a nonzero class in
	$(I_X)_e/(I_Y)_e$ for some $1\le e<b$.
	Since $Y$ is integral, there exists a closed point
	$p\in Y\setminus X$ with $G(p)\ne0$.
	
	As $L+re\le L+r(b-1)\le n$,
	Lemma~\ref{lem:relative-contact54}, applied with $W=X$
	and $s=e$, gives a line $\ell\subset Y$ through $p$
	having contact length at least $e+1$ with $X$.
	Thus $G|_\ell$ is a section of $\OO_\ell(e)$ vanishing
	on a subscheme of length $e+1$. It must vanish identically,
	contradicting $G(p)\ne0$. This proves (1).
	
	\smallskip
	\noindent\emph{(2) Conormal independence.}
	Let $G$ represent a nonzero class in $V_b$, and let
	\[
	u_G\in H^0(X,E^*(b))
	\]
	be its relative conormal section. Suppose that its zero
	scheme is nonempty. We first show that it has a reduced
	irreducible component $W$ satisfying
	\[
	\dim W\ge L+r(b-1).
	\]
	
	Under \eqref{eq:strict-budget123}, the height theorem
	immediately gives
	\[
	\dim W\ge n-r\ge L+r(b-1).
	\]
	Consider now the boundary case $L+rb=n+1$ with
	$c_r(E^*(b))=0$. If every component of the zero scheme
	had codimension $r$, then, since $X$ is smooth and the
	zero scheme is locally defined by $r$ equations, it
	would be a regular zero locus. Its effective fundamental
	cycle would therefore represent $c_r(E^*(b))$, giving
	\[
	\int_X c_r(E^*(b))H^{n-r}
	=\deg_H Z(u_G)>0,
	\]
	contrary to the assumed vanishing of the top Chern class.
	Hence some component $W$ satisfies
	\[
	\dim W\ge n-r+1=L+r(b-1).
	\]
	
	In either case, choose $p\in Y\setminus X$ with $G(p)\ne0$.
	Applying Lemma~\ref{lem:relative-contact54} to $W$ with
	$s=b-1$, we obtain a line $\ell\subset Y$ through $p$
	having contact length at least $b$ with $X$ at some
	point $x\in W$.
	
	Choose local regular generators $g_1,\ldots,g_r$ of
	$\mathcal I_{X/Y}$ near $x$ and, after trivializing
	$\OO_Y(b)$, write
	\[
	G=\sum_{i=1}^r h_i g_i.
	\]
	Since $u_G(x)=0$ and the classes of the $g_i$ form a
	conormal basis, each $h_i$ vanishes at $x$. On the other
	hand, the contact condition implies that each $g_i|_\ell$
	vanishes to order at least $b$ at $x$. Consequently,
	\[
	\operatorname{ord}_x(G|_\ell)\ge b+1.
	\]
	Since $G|_\ell\in H^0(\ell,\OO_\ell(b))$, it follows that
	$G|_\ell=0$, contradicting $G(p)\ne0$.
	
	We have thus proved that every nonzero class in $V_b$
	has a nowhere vanishing conormal section. This is
	equivalent to fiberwise injectivity of the evaluation
	map
	\[
	V_b\otimes\OO_X\longrightarrow E^*(b).
	\]
	It is therefore a subbundle inclusion, and the asserted
	nonsingularity follows.
	
	\smallskip
	\noindent\emph{(3) The multiplicity bound.}
	Put $v=\dim V_b$. Dualizing and twisting the subbundle
	inclusion in (2), we obtain an exact sequence
	\[
	0\longrightarrow K\longrightarrow E
	\longrightarrow\OO_X(b)^{\oplus v}\longrightarrow0,
	\]
	where $K$ is a vector bundle of rank $r-v$.
	
	By the Whitney formula,
	\[
	c(E)=(1+bH)^v c(K).
	\]
	Since the Chern classes of $E$ are scalar, those of $K$
	are also scalar; write $c_j(K)=k_jH^j$.
	Moreover, $k_j=0$ for $r-v<j\le r$, by the rank of $K$.
	As $r\le n$, we have $H^j\ne0$ for $0\le j\le r$.
	Comparing scalar coefficients through degree $r$ gives
	the polynomial identity
	\[
	\prod_{i=1}^r(1+\gamma_i t)
	=(1+bt)^v\sum_{j=0}^{r-v}k_jt^j
	\quad\text{in }\QQ[t].
	\]
	Thus $(1+bt)^v$ divides the scalar Chern polynomial
	of $E$, proving that at least $v$ of the formal normal
	degrees $\gamma_i$ are equal to $b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:full-extraction54}]
	The proof proceeds by extracting defining equations successively
	in degree blocks. We first establish the existence of sufficiently
	many equations by comparing $X$ with a model complete intersection.
	We then use Proposition~\ref{prop:relative-first54} to ensure their
	conormal independence and show that each intermediate complete
	intersection is integral.
	
	\smallskip
	\noindent\emph{Step 1: Comparison with a model complete intersection.}
	Since $n\ge c+2$, the Barth--Larsen theorem gives
	$\operatorname{Pic}(X)=\ZZ[\OO_X(1)]$; see
	\cite[Theorem 2.1]{Park}. By adjunction,
	\[
	-K_X=i_XH,\qquad i_X=n+1-a_1.
	\]
	At the start of the last degree block, of size $r$, the left
	side of \eqref{eq:suffix54} equals $a_1+r$.
	Thus $i_X\ge r\ge1$, and hence $X$ is Fano.
	
	Let $Z\subset\PP^{n+c}$ be a smooth model CI of type
	$(b_1,\ldots,b_c)$. By adjunction,
	\[
	-K_Z=\OO_Z\left(n+c+1-\sum_{i=1}^c b_i\right)
	=\OO_Z(i_X).
	\]
	Since $i_X\ge1$, the model $Z$ is also Fano.
	The tangent sequence gives
	\[
	c(T_X)=
	\frac{(1+H)^{n+c+1}}{\prod_{i=1}^c(1+b_iH)}.
	\]
	Thus $X$ and $Z$ have the same scalar tangent Chern classes
	and the same degree. By Hirzebruch--Riemann--Roch,
	\[
	\chi(X,\OO_X(e))=\chi(Z,\OO_Z(e))
	\qquad(e\in\ZZ).
	\]
	Since both varieties are Fano, Kodaira vanishing yields
	\[
	h^0(X,\OO_X(e))=h^0(Z,\OO_Z(e))
	\qquad(e\ge0).
	\]
	
	Moreover, $Z$ is projectively normal. Comparing the restriction
	maps from the ambient polynomial ring therefore gives
	\begin{equation}\label{eq:compare54}
		\dim(I_X)_e\ge\dim(I_Z)_e
		\qquad(e\ge0).
	\end{equation}
	Importantly, no projective normality assumption on $X$ is needed.
	
	\smallskip
	\noindent\emph{Step 2: Extracting equations of the next degree.}
	Suppose inductively that we have constructed a regular sequence
	of $k$ homogeneous equations of degrees $b_1,\ldots,b_k$,
	defining an integral CI $Y$ that contains $X$ and is smooth
	along $X$. We start with $k=0$ and $Y=\PP^{n+c}$.
	
	If $k<c$, the relative normal sequence gives
	\[
	E=\NN_{X/Y},\qquad
	c(E)=\prod_{i=k+1}^c(1+b_iH).
	\]
	Put
	\[
	r=c-k,\qquad b=b_{k+1},\qquad
	L=\sum_{i=1}^k(b_i-1),
	\]
	and let $q$ be the multiplicity of $b$ among the remaining
	degrees.
	
	Since $b_i\ge b$ for every $i>k$, we have
	\[
	c_r(E(-j))=
	\left(\prod_{i=k+1}^c(b_i-j)\right)H^r
	\qquad(1\le j<b),
	\]
	with strictly positive scalar coefficients. Moreover,
	\[
	c_r(E^*(b))=
	\left(\prod_{i=k+1}^c(b-b_i)\right)H^r=0.
	\]
	The degree-block inequality \eqref{eq:suffix54} gives
	$L+rb\le n+1$. Hence Proposition~\ref{prop:relative-first54}
	applies, and the conormal evaluation
	\[
	V_b\otimes\OO_X\longrightarrow E^*(b),
	\qquad V_b=(I_X)_b/(I_Y)_b,
	\]
	is a subbundle inclusion.
	
	We now show that there are at least $q$ independent relative
	equations of degree $b$. Let $Y_Z$ be the partial model CI
	defined by the first $k$ equations of $Z$.
	Since $Y$ and $Y_Z$ are complete intersections of the same
	type, their homogeneous ideals have identical Hilbert functions.
	Furthermore,
	\[
	\dim (I_Z)_b/(I_{Y_Z})_b=q,
	\]
	because exactly $q$ of the remaining minimal generators of
	$I_Z$ have degree $b$, while all others have larger degrees.
	Consequently, \eqref{eq:compare54} gives
	\[
	\begin{aligned}
		\dim V_b
		&=\dim(I_X)_b-\dim(I_Y)_b\\
		&\ge\dim(I_Z)_b-\dim(I_{Y_Z})_b\\
		&=q.
	\end{aligned}
	\]
	In fact, the multiplicity bound in
	Proposition~\ref{prop:relative-first54} also gives
	$\dim V_b\le q$, so $\dim V_b=q$.
	
	Choose homogeneous representatives of a basis of $V_b$.
	Their relative conormals are independent at every point of $X$.
	Together with the first $k$ equations, they therefore have
	independent ambient differentials along $X$. Their common
	zero scheme $Y'$ is consequently smooth of codimension $k+q$
	in a neighborhood of $X$.
	
	\smallskip
	\noindent\emph{Step 3: The intermediate complete intersection is integral.}
	Write $N=n+c$. Every irreducible component of $Y'$ has dimension
	at least $N-k-q$. Since $n\ge k+q$, the projective dimension
	theorem implies that every such component meets $X$.
	
	As $Y'$ is smooth of codimension $k+q$ along $X$, every
	component must have dimension exactly $N-k-q$.
	Thus the $k+q$ defining forms generate an ideal of height
	$k+q$ in the ambient polynomial ring and form a regular sequence.
	The resulting homogeneous quotient is Cohen--Macaulay of
	dimension $N+1-k-q\ge2$, so the defining ideal is saturated.
	Hence $Y'$ is a complete intersection.
	
	It remains to establish integrality. Every irreducible component
	of $Y'$ meets $X$, but two distinct components cannot meet at a
	smooth point of $Y'$. Therefore their intersections with $X$
	form a partition of $X$ into nonempty disjoint closed subsets.
	Since $X$ is irreducible, $Y'$ has only one irreducible component.
	
	Moreover, $Y'$ is generically reduced because it is smooth
	along $X$, and its Cohen--Macaulay property excludes embedded
	associated primes. Hence $Y'$ is reduced and therefore integral.
	
	This completes the induction, with $k$ replaced by $k+q$.
	After all degree blocks have been extracted, we obtain an
	integral CI of type $(b_1,\ldots,b_c)$ containing $X$ and having
	the same dimension as $X$. Since both schemes are integral,
	they coincide scheme-theoretically.
	
	\smallskip
	\noindent\emph{Step 4: Sufficient conditions for the degree-block inequalities.}
	At the start of any degree block, retain the notation
	$b=b_{k+1}$, $r=c-k$, and let $q$ be the multiplicity of $b$
	among the remaining degrees. The left side of
	\eqref{eq:suffix54} can be written as
	\[
	\begin{aligned}
		L+rb
		&=a_1+r-\sum_{i=k+1}^c(b_i-b)\\
		&\le a_1+r-(r-q)\\
		&=a_1+q,
	\end{aligned}
	\]
	because each of the $r-q$ strictly larger degrees exceeds
	$b$ by at least one.
	
	If $i_X\ge q_{\max}$, then
	\[
	L+rb\le a_1+q\le a_1+i_X=n+1.
	\]
	Thus every degree-block inequality holds.
	
	Since $q_{\max}\le c$, the condition
	\[
	\sum_{i=1}^c b_i\le n+1
	\quad\Longleftrightarrow\quad i_X\ge c
	\]
	is sufficient. Finally, if the degrees are pairwise distinct,
	then $q_{\max}=1$, so the Fano condition $i_X\ge1$ is sufficient.
	This proves all the assertions.
\end{proof}

\begin{corollary}\label{cor:quad130}
Let $X\subset\PP^{n+c}_{\CC}$ be smooth, irreducible and nondegenerate, with $n\ge3c-1$ and $c\ge2$. Put $q_2=\dim(I_X)_2$. The conormal evaluation
\[
 (I_X)_2\otimes\OO_X\longrightarrow N_X^*(2)
\]
is injective on every fiber. At least $q_2$ formal normal degrees equal two, and
\begin{equation}\label{eq:quad-bound130}
 q_2\le\min\{c,v_2(d)\},
\end{equation}
where $v_2$ denotes the $2$-adic valuation. If $q_2=c$, all formal normal degrees equal two and $d=2^c$.
\end{corollary}
\begin{proof}
	We first prove that every nonzero quadric containing $X$
	has a nowhere vanishing conormal section. The key ingredient
	is Zak's theorem on tangencies, which allows us to establish
	quadratic rigidity independently of the relative-contact
	construction.
	
	Suppose, to the contrary, that a nonzero quadric
	$G\in(I_X)_2$ has a conormal section vanishing somewhere
	on $X$. Since $X$ is smooth, this section vanishes at
	$x\in X$ precisely when the ambient differential of $G$
	vanishes at $x$. Choose a reduced irreducible component
	$W$ of its zero locus
	\[
	X\cap\operatorname{Sing}(V(G)).
	\]
	As the conormal section takes values in the rank-$c$ bundle
	$N_X^*(2)$, the height theorem gives
	\[
	\dim W\ge n-c.
	\]
	
	We claim that
	\[
	T_xX\subset V(G)\qquad\text{for every }x\in W.
	\]
	Indeed, write $x=[v]$ and let $\widehat X$ be the affine
	cone over $X$. Since $\widehat X$ is smooth at $v\ne0$,
	every tangent vector $u\in T_v\widehat X$ extends to a
	formal arc $v+tu+O(t^2)$ in $\widehat X$.
	As $G$ is quadratic and its differential vanishes at $v$,
	the coefficient of $t^2$ in
	\[
	G(v+tu+O(t^2))=0
	\]
	is precisely $G(u)$. Thus $G(u)=0$ for every
	$u\in T_v\widehat X$, proving the claim after
	projectivization.
	
	Consider the tangent incidence variety
	\[
	\mathcal T_W=
	\{(x,p)\in W\times\PP^N:p\in T_xX\},
	\]
	and let $T$ be its reduced image under the second projection.
	Since the first projection is a $\PP^n$-bundle over $W$,
	we have
	\[
	\dim\mathcal T_W=n+\dim W.
	\]
	Moreover, $T$ is closed and irreducible, and the preceding
	claim gives $T\subset V(G)$. In particular,
	$\dim T\le N-1$.
	
	For a general smooth point $p\in T$, the corresponding
	fibre has dimension
	\[
	\begin{aligned}
		\dim\mathcal T_W-\dim T
		&\ge n+(n-c)-(N-1)\\
		&=n-2c+1.
	\end{aligned}
	\]
	For every $x$ in this fibre, the linear space $T_xX$
	is contained in $T$ and passes through $p$. Hence
	$T_xX\subset T_pT$. Since $\dim T\le N-1$, we may
	choose a hyperplane $\Lambda$ containing $T_pT$.
	This hyperplane is therefore tangent to $X$ along
	a locus of dimension at least $n-2c+1$.
	
	On the other hand, Zak's theorem on tangencies
	\cite[Chapter I, Corollary 1.8]{Zak} bounds the dimension
	of this contact locus by $N-1-n=c-1$. Consequently,
	\[
	n-2c+1\le c-1,
	\]
	which gives $n\le3c-2$, contrary to our hypothesis
	$n\ge3c-1$. Thus every nonzero quadric containing $X$
	has a nowhere vanishing conormal section.
	
	It follows that the conormal evaluation
	\[
	(I_X)_2\otimes\OO_X\longrightarrow N_X^*(2)
	\]
	is injective on every fibre, and hence is a subbundle
	inclusion. In particular, $q_2\le c$. Dualizing and
	twisting, we obtain an exact sequence
	\[
	0\longrightarrow K\longrightarrow N_X
	\longrightarrow\OO_X(2)^{\oplus q_2}
	\longrightarrow0,
	\]
	where $K$ is a vector bundle of rank $c-q_2$.
	
	By Lemma~\ref{lem:scalar140}, the Chern classes of $N_X$
	are integral scalar classes. The Whitney formula gives
	\[
	c(N_X)=(1+2H)^{q_2}c(K).
	\]
	Comparing scalar coefficients through degree $c$ and using
	the rank of $K$, we conclude that the scalar normal Chern
	polynomial is divisible by $(1+2t)^{q_2}$.
	
	Equivalently, the monic integral normal-degree polynomial
	is divisible by $(z-2)^{q_2}$. Since its constant term is
	$(-1)^cd$, monic division in $\ZZ[z]$ gives
	$2^{q_2}\mid d$. Therefore
	\[
	q_2\le\min\{c,v_2(d)\},
	\]
	which proves \eqref{eq:quad-bound130}.
	
	Finally, if $q_2=c$, all the formal normal degrees are
	equal to two, and hence $d=2^c$.
\end{proof}

\section{Hilbert characters and global arithmetic rigidity}\label{sec:arith}
The scalar normal Chern data lead to two complementary splitting tests. The Hilbert polynomial determines a finite jet of an exponential polynomial, which becomes an exact identity when it has sufficiently few exponents. Integral $K$-theory supplies a second test through binomial traces: sufficiently small integral traces vanish and constrain bounded roots. We first establish the two sources of arithmetic information, then state the corresponding splitting criteria.

\begin{lemma}\label{lem:binomint}
In the scalar Chern-data setup of Section~\ref{sec:reduction}, assume $X$ is Fano, $n\ge3c-2$ and $c\ge2$. Set $s=a_1$, $w=c+s$, $N=n+c$ and let $b_i=1+\alpha_i$. Let
\[
 h(q)=(1-q)^{n+1}\sum_{v\ge0} h^0(X,\OO_X(v))q^v.
\]
Then $h\in\ZZ_{\ge0}[q]$, $\deg h=s$, $h(1)=d$, $h_0=1$, $h_1=c$ (with coefficients outside the degree range read as zero), and $h(q)=q^s h(q^{-1})$. In the formal power series ring at $q=1$ one has
\begin{equation}\label{eq:finitejet55}
 \prod_{i=1}^c(q^{b_i}-1)\equiv (q-1)^c h(q)\pmod{(q-1)^{N+1}}.
\end{equation}
The right hand side is a polynomial of degree $w$.
\end{lemma}
\begin{proof}
	The proof consists of three steps. We first establish the
	polynomiality of $h(q)$, then derive the finite Hilbert-character
	identity from Riemann--Roch, and finally prove the nonnegativity
	of its coefficients.
	
	\smallskip
	\noindent\emph{Step 1: Polynomiality of the Hilbert numerator.}
	By Lemma~\ref{lem:scalar140}, all normal Chern classes are
	integral scalar classes, and the Fano index is
	$i_X=n+1-s\ge1$.
	
	Let $P_X(v)=\chi(X,\OO_X(v))$ be the Hilbert polynomial of $X$.
	Kodaira vanishing gives
	\[
	P_X(v)=h^0(X,\OO_X(v))\qquad(v\ge0)
	\]
	and
	\[
	P_X(v)=0\qquad(1-i_X\le v<0).
	\]
	Consequently,
	\[
	h(q)=(1-q)^{n+1}\sum_{v\ge0}P_X(v)q^v
	\]
	has integer coefficients.
	
	For every $j\ge s+1=n+2-i_X$, the coefficient of $q^j$
	coincides with the full $(n+1)$st backward difference of
	$P_X$ at $j$. Indeed, the omitted negative arguments are
	at least $j-(n+1)\ge1-i_X$, and hence contribute zero.
	Since $P_X$ has degree $n$, this difference vanishes.
	Thus
	\[
	h(q)=\sum_{j=0}^s h_jq^j\in\ZZ[q].
	\]
	Comparing coefficients in the generating series
	\[
	\sum_{v\ge0}P_X(v)q^v
	=\frac{h(q)}{(1-q)^{n+1}}
	\]
	for $v\ge s$, and hence as polynomials in $v$, gives
	\begin{equation*}
		P_X(v)=\sum_{j=0}^s h_j\binom{v+n-j}{n}.
	\end{equation*}
	
	\smallskip
	\noindent\emph{Step 2: The finite Hilbert-character identity.}
	Put
	\[
	\Theta(x)=\frac{x}{1-e^{-x}}.
	\]
	Using the normal and Euler sequences, together with
	$\prod_{i=1}^c b_i=d$, Hirzebruch--Riemann--Roch gives
	\begin{align*}
		P_X(v)
		&=d[x^n]e^{vx}
		\frac{\Theta(x)^{N+1}}
		{\prod_{i=1}^c\Theta(b_i x)}\\
		&=[x^n]e^{vx}\Theta(x)^{n+1}
		\frac{\prod_{i=1}^c(1-e^{-b_i x})}
		{(1-e^{-x})^c}.
	\end{align*}
	The last ratio is a well-defined formal power series,
	since each $b_i\ne0$ and the common factor $x^c$ cancels.
	
	On the other hand, applying Riemann--Roch on $\PP^n$ gives
	\[
	\binom{v+n-j}{n}
	=[x^n]e^{(v-j)x}\Theta(x)^{n+1}.
	\]
	Substituting this into the expression for $P_X(v)$ obtained
	in Step~1, we find
	\[
	P_X(v)=[x^n]e^{vx}\Theta(x)^{n+1}h(e^{-x}).
	\]
	
	The two expressions for $P_X(v)$ therefore imply
	\[
	[x^n]e^{vx}\Theta(x)^{n+1}D(x)=0,
	\]
	where
	\[
	D(x)=
	\frac{\prod_{i=1}^c(1-e^{-b_i x})}{(1-e^{-x})^c}
	-h(e^{-x}).
	\]
	Comparing coefficients of $v^l$ for $0\le l\le n$ yields
	\[
	[x^{n-l}]\Theta(x)^{n+1}D(x)=0.
	\]
	Since $\Theta(0)=1$, the series $\Theta(x)^{n+1}$ is
	invertible. Hence
	\[
	D(x)\equiv0\pmod{x^{n+1}}.
	\]
	
	Making the substitution $q=e^{-x}$, we obtain
	\[
	U(q):=\prod_{i=1}^c\frac{q^{b_i}-1}{q-1}
	\equiv h(q)\pmod{(q-1)^{n+1}},
	\]
	as formal power series at $q=1$. Multiplying by $(q-1)^c$
	gives
	\[
	\prod_{i=1}^c(q^{b_i}-1)
	\equiv(q-1)^ch(q)\pmod{(q-1)^{N+1}},
	\]
	which is precisely \eqref{eq:finitejet55}.
	
	Since $\sum_i b_i=c+s$, the formal identity
	\[
	U(q)=q^sU(q^{-1})
	\]
	implies
	\[
	h(q)\equiv q^sh(q^{-1})
	\pmod{(q-1)^{n+1}}.
	\]
	Both sides are polynomials of degree at most $s\le n$.
	They must therefore coincide, proving the reciprocity
	\[
	h(q)=q^sh(q^{-1}).
	\]
	
	Moreover, $h_0=h^0(X,\OO_X)=1$, so reciprocity gives
	$\deg h=s$. Evaluating the congruence at $q=1$ yields
	\[
	h(1)=U(1)=\prod_{i=1}^c b_i=d.
	\]
	Finally, Zak's linear-normality theorem
	\cite[Theorem 2.2]{Park}, applicable since
	$n\ge3c-2\ge2c-1$, gives
	$h^0(X,\OO_X(1))=n+c+1$. Thus
	\[
	h_1=h^0(X,\OO_X(1))-(n+1)=c.
	\]
	
	\smallskip
	\noindent\emph{Step 3: Nonnegativity of the coefficients.}
	We reduce the assertion to a curve section, without assuming
	projective normality or a splitting of any vector bundle.
	
	By Kodaira vanishing and Serre duality,
	\[
	H^i(X,\OO_X(v))=0
	\qquad(0<i<n,\ v\in\ZZ).
	\]
	Choose a flag of general smooth integral hyperplane sections
	from $X$ down to a smooth integral curve $C$.
	At each stage, the hyperplane exact sequence
	\[
	0\longrightarrow\OO_T(v-1)
	\longrightarrow\OO_T(v)
	\longrightarrow\OO_{T'}(v)
	\longrightarrow0
	\]
	propagates intermediate cohomology vanishing to the
	hyperplane section $T'$ and gives
	\[
	h^0(T',\OO_{T'}(v))
	=h^0(T,\OO_T(v))-h^0(T,\OO_T(v-1)).
	\]
	Applying this identity at each of the $n-1$ cuts, and
	using the absence of sections of negative twists, we obtain
	\[
	h(q)=(1-q)^2\sum_{v\ge0}h^0(C,\OO_C(v))q^v.
	\]
	
	Choose two linear forms $L_1,L_2$ with no common zero
	on $C$. The associated Koszul sequence
	\[
	0\longrightarrow\OO_C(v-2)
	\xrightarrow{(-L_2,L_1)}
	\OO_C(v-1)^2
	\xrightarrow{(L_1,L_2)}
	\OO_C(v)\longrightarrow0
	\]
	is exact. Taking global sections, we obtain
	\[
	\begin{aligned}
		h_v
		&=h^0(C,\OO_C(v))
		-2h^0(C,\OO_C(v-1))
		+h^0(C,\OO_C(v-2))\\
		&=\dim\operatorname{coker}\left(
		H^0(C,\OO_C(v-1))^{\oplus2}
		\longrightarrow H^0(C,\OO_C(v))
		\right)\\
		&\ge0.
	\end{aligned}
	\]
	Thus every coefficient of $h(q)$ is a nonnegative integer.
	
	This completes the proof of all the assertions.
\end{proof}

\begin{lemma}\label{lem:skeletal-K}
Assume $n\ge3c-2$ and $c\ge2$, and set $m=\lfloor(n-c)/2\rfloor$.
For every virtual topological bundle $W$ on $X$, its Chern character through cohomological degree $2m$ can be written as $C_W(H)$, and
\[
 C_W(\log(1+t))\in\ZZ[t]/(t^{m+1}).
\]
In particular, with $E=\NN_X(-1)$ and the formal roots $\alpha_i$ as above,
\begin{equation}\label{eq:individual-binom}
 \sum_{i=1}^c(1+t)^{\alpha_i}\in\ZZ[t]/(t^{m+1}),\qquad
 \sum_{i=1}^c\binom{\alpha_i}{k}\in\ZZ\quad(0\le k\le m).
\end{equation}
\end{lemma}
\begin{proof}
	The idea is to transfer the problem from $X$ to a projective
	space $\PP^m$, whose topological $K$-ring has an explicit
	integral basis.
	
	\smallskip
	\noindent\emph{Step 1: Constructing a topological lift.}
	Put $q_0=n-c$. By the homotopy form of the Barth--Larsen
	theorem \cite{BarthLarsen,Larsen}, in the form stated in
	\cite[Theorem 4]{Catanese}, the inclusion
	$i:X\hookrightarrow\PP^N$ induces isomorphisms on homotopy
	groups through degree $q_0$ and a surjection in degree
	$q_0+1$. The long exact sequence of homotopy groups
	therefore shows that the homotopy fibre of $i$ is
	$q_0$-connected. Here all varieties are regarded as
	complex analytic spaces.
	
	Replace $i$ by its mapping-path fibration and pull it back
	along the standard inclusion $j:\PP^m\hookrightarrow\PP^N$.
	Since $\PP^m$ has real CW dimension
	\[
	2m\le q_0,
	\]
	obstruction theory guarantees that the resulting fibration
	admits a section: the obstruction to extending a section
	over an $a$-dimensional cell lies in the $(a-1)$st homotopy
	group of the fibre, which vanishes for $1\le a\le2m$.
	
	Consequently, there exists a continuous map
	\[
	g:\PP^m\longrightarrow X,\qquad i\circ g\simeq j.
	\]
	In particular,
	\[
	g^*H=\eta,\qquad
	\eta=c_1(\OO_{\PP^m}(1)).
	\]
	We emphasize that $g$ is only required to be continuous;
	no algebraic lift is needed.
	
	\smallskip
	\noindent\emph{Step 2: Integrality from topological $K$-theory.}
	The cohomological Barth--Larsen theorem ensures that the
	Chern character of $W$ is scalar through cohomological
	degree $2m$. By the standard presentation of the complex
	topological $K$-ring of projective space
	\cite[Section 2.3, Proposition 2.24]{Hatcher},
	\[
	K^0(\PP^m)=\ZZ[\xi]/(\xi^{m+1}),
	\qquad \xi=[\OO_{\PP^m}(1)]-1.
	\]
	We may therefore write
	\[
	g^*W=\sum_{k=0}^m u_k\xi^k,\qquad u_k\in\ZZ.
	\]
	By naturality of the Chern character and the identity
	$\operatorname{ch}(\xi)=e^\eta-1$, we obtain
	\[
	C_W(\eta)=\operatorname{ch}(g^*W)
	=\sum_{k=0}^m u_k(e^\eta-1)^k
	\quad\text{in }\QQ[\eta]/(\eta^{m+1}).
	\]
	Making the substitution $\eta=\log(1+t)$ gives
	\[
	C_W(\log(1+t))
	\equiv\sum_{k=0}^m u_kt^k\pmod{t^{m+1}}.
	\]
	Since all $u_k$ are integers, this proves the required
	integrality assertion.
	
	Finally, for $W=E$, the splitting principle gives
	\[
	C_E(x)\equiv\sum_{i=1}^c e^{\alpha_i x}
	\pmod{x^{m+1}},
	\]
	where the $\alpha_i$ are the formal scalar Chern roots
	of $E$. Substituting $x=\log(1+t)$, we obtain
	\[
	\begin{aligned}
		C_E(\log(1+t))
		&\equiv\sum_{i=1}^c(1+t)^{\alpha_i}\\
		&\equiv\sum_{k=0}^m
		\left(\sum_{i=1}^c\binom{\alpha_i}{k}\right)t^k
		\pmod{t^{m+1}}.
	\end{aligned}
	\]
	Comparing coefficients through degree $m$ yields
	\[
	\sum_{i=1}^c\binom{\alpha_i}{k}\in\ZZ
	\qquad(0\le k\le m),
	\]
	which proves \eqref{eq:individual-binom}. These are precisely
	the Schwarzenberger integrality conditions
	\cite[Chapter I, Section 6.1]{OSS} through order $m$.
\end{proof}

\begin{lemma}\label{lem:quadbudget130}
Retain \eqref{eq:reduce}, and put $s=a_1$, $v=v_2(d)$ and $C_2=\binom{c+1}{2}$. Then $s\ge4$ and
\begin{equation}\label{eq:hilbertquad130}
 q_2\ge C_2-h_2,\qquad h_2\ge C_2-v.
\end{equation}
Moreover, $h_2=d-2-2c$ if $s=4$, and $2h_2\le d-2-2c$ if $s\ge5$. In particular
\begin{equation}\label{eq:degreequad130}
 d\ge C_2+2+2c-v,\qquad
 d\ge c^2+3c+2-2v\quad\text{if }s\ge5.
\end{equation}
\end{lemma}
\begin{proof}
	By Lemma~\ref{lem:binomint}, the polynomial $h$ is reciprocal,
	with $h_0=1$, $h_1=c$, and
	\[
	h_j\ge0,\qquad \sum_{j=0}^s h_j=d.
	\]
	Moreover, $s>0$ by Lemma~\ref{lem:pf}. If $s=1$, reciprocity
	gives $c=h_1=h_0=1$. If $s=2$ or $s=3$, it gives
	$d=c+2$ or $d=2c+2$, respectively. All three cases contradict
	\eqref{eq:reduce}. Hence $s\ge4$.
	
	If $s=4$, reciprocity gives
	\[
	h(q)=1+cq+h_2q^2+cq^3+q^4,
	\]
	and therefore $h_2=d-2-2c$. If $s\ge5$, the coefficients
	$h_2$ and $h_{s-2}$ occur at distinct indices and are equal.
	By the nonnegativity of the remaining coefficients, we obtain
	\[
	d\ge h_0+h_1+h_2+h_{s-2}+h_{s-1}+h_s
	=2+2c+2h_2.
	\]
	This proves the asserted bounds on $h_2$.
	
	We now relate $h_2$ to the number of quadrics containing $X$.
	The generating series defining $h$ gives
	\[
	h^0(X,\OO_X(2))
	=\binom{n+2}{2}+c(n+1)+h_2.
	\]
	Since $(I_X)_2$ is the kernel of the restriction map
	$S_2\to H^0(X,\OO_X(2))$, we have
	\[
	\begin{aligned}
		q_2
		&\ge\dim S_2-h^0(X,\OO_X(2))\\
		&=\binom{n+c+2}{2}-\binom{n+2}{2}
		-c(n+1)-h_2\\
		&=C_2-h_2.
	\end{aligned}
	\]
	Notice that this inequality does not require $X$ to be
	$2$-normal. Combining it with the quadratic rigidity bound
	$q_2\le v$ from Corollary~\ref{cor:quad130}, we obtain
	\[
	h_2\ge C_2-v.
	\]
	
	Finally, since $s\ge4$, the preceding coefficient bounds give
	\[
	d\ge2+2c+h_2\ge C_2+2+2c-v.
	\]
	If $s\ge5$, the stronger bound yields
	\[
	d\ge2+2c+2h_2
	\ge c^2+3c+2-2v.
	\]
	This proves \eqref{eq:degreequad130} and completes the proof.
\end{proof}

\begin{theorem}\label{thm:hilbert55}
Let $X\subset\PP^{n+c}$ be smooth, irreducible, nondegenerate and Fano, with $n\geq3c-2$, $c\geq2$. Let $b_i=1+\alpha_i$ be its formal normal degrees, $w=\sum_i b_i=c+a_1$, and $i_X=n+1-a_1$. If
\begin{equation}\label{eq:index55}
 i_X\geq 2^c-1,
\end{equation}
then $X$ is a numerical complete intersection. No separate degree bound, sector-angle hypothesis, or asymptotic threshold is needed. More generally, put $A=\{0,1,\ldots,w\}$ and let $u$ be the number of distinct subset sums $\sum_{i\in J} b_i$ outside $A$. If $i_X\ge u+1$, the numerical CI property holds.
\end{theorem}
\begin{proof}
	The proof has two main steps. We first show that sufficiently
	many vanishing Taylor coefficients force the finite
	Hilbert-character identity to become an exact identity.
	We then use the zeros of the resulting exponential polynomial
	to establish the integrality of the formal normal degrees.
	
	\smallskip
	\noindent\emph{Step 1: From a finite identity to an exact identity.}
	By Lemma~\ref{lem:binomint}, we have
	\[
	\prod_{i=1}^c(q^{b_i}-1)
	\equiv Q(q)\pmod{(q-1)^{N+1}},
	\qquad Q(q)=(q-1)^ch(q),
	\]
	where $Q(q)$ is a nonzero polynomial of degree $w=c+s$.
	
	Substituting $q=e^z$, we obtain an exponential polynomial
	\[
	F(z):=\prod_{i=1}^c(e^{b_i z}-1)-Q(e^z)
	=\sum_{\lambda}u_\lambda e^{\lambda z},
	\]
	which vanishes to order at least $N+1$ at $z=0$.
	The exponents occurring in $F$ belong to the union of
	the subset sums of $b_1,\ldots,b_c$ and the integer set
	\[
	A=\{0,1,\ldots,w\}.
	\]
	
	Suppose that $F$ has $M\le N+1$ distinct exponents
	$\lambda_1,\ldots,\lambda_M$. The vanishing conditions give
	\[
	\sum_{i=1}^M u_{\lambda_i}\lambda_i^j=0
	\qquad(0\le j<M).
	\]
	Since the $\lambda_i$ are distinct, the corresponding
	Vandermonde matrix is invertible. Hence every coefficient
	$u_{\lambda_i}$ is zero, and $F$ vanishes identically.
	
	Let $u$ be the number of distinct subset sums outside $A$.
	The number of distinct exponents in $F$ is at most $w+1+u$.
	Since
	\[
	N-w=i_X-1,
	\]
	the condition $i_X\ge u+1$ guarantees that
	$w+1+u\le N+1$. We therefore obtain the exact identity
	\begin{equation*}
		\prod_{i=1}^c(e^{b_i z}-1)=Q(e^z).
	\end{equation*}
	
	In particular, since both $0$ and $w=\sum_i b_i$ are
	distinct subset sums belonging to $A$, we have
	$u\le2^c-2$. Thus the condition
	\[
	i_X\ge2^c-1
	\]
	is sufficient, proving the criterion \eqref{eq:index55}.
	
	\smallskip
	\noindent\emph{Step 2: Integrality and positivity of the normal degrees.}
	The exact identity above holds for every $z\in\CC$.
	Fix $i$ and recall that $b_i\ne0$. Substituting
	\[
	z=\frac{2\pi\sqrt{-1}\,k}{b_i},
	\qquad k\in\ZZ,
	\]
	gives
	\[
	Q\left(e^{2\pi\sqrt{-1}\,k/b_i}\right)=0
	\qquad(k\in\ZZ).
	\]
	Since $Q$ is a nonzero polynomial, it has only finitely
	many zeros. Consequently, there exist distinct integers
	$k,l$ such that
	\[
	e^{2\pi\sqrt{-1}\,k/b_i}
	=e^{2\pi\sqrt{-1}\,l/b_i}.
	\]
	By the periodicity of the complex exponential,
	\[
	\frac{k-l}{b_i}\in\ZZ.
	\]
	It follows that $b_i\in\QQ$. Since $b_i$ is an algebraic
	integer, we conclude that $b_i\in\ZZ$.
	As $i$ was arbitrary, all the formal normal degrees
	are integers.
	
	Finally, put $\alpha_i=b_i-1$. Since
	$a_c=\prod_i\alpha_i>0$, none of the $\alpha_i$ is zero.
	If some $\alpha_i$ were negative, the polynomial
	\[
	P(t)=\prod_{i=1}^c(1+\alpha_i t)
	=\sum_{j=0}^c a_jt^j
	\]
	would vanish at the positive number $-1/\alpha_i$,
	contradicting the positivity of its coefficients.
	Hence $\alpha_i\ge1$, and therefore $b_i\ge2$ for every $i$.
	
	Thus all formal normal degrees are integers at least two,
	and $X$ is a numerical complete intersection.
\end{proof}

\begin{corollary}\label{cor:repeat131}
In the setting of Theorem~\ref{thm:hilbert55}, suppose at least $K$ of the $b_i$ equal a positive integer $b$, with $1\le K<c$ and $Kb\le w$. If
\begin{equation}\label{eq:repeat131}
 i_X\ge (K+1)(2^{c-K}-2)+1,
\end{equation}
then $X$ is a numerical complete intersection. If $K=c$, numerical splitting is already known.
\end{corollary}
\begin{proof}
	Choose $K$ copies of the integral degree $b$, and denote the
	remaining $r=c-K$ formal normal degrees by
	$\beta_1,\ldots,\beta_r$. Every subset sum of the original
	normal degrees can be written as
	\[
	jb+\sum_{i\in J}\beta_i,
	\qquad 0\le j\le K,\quad J\subseteq\{1,\ldots,r\}.
	\]
	There are at most $(K+1)2^r$ such expressions.
	
	For $J=\varnothing$ and $J=\{1,\ldots,r\}$, these
	expressions become, respectively,
	\[
	jb\qquad\text{and}\qquad w-Kb+jb,
	\qquad 0\le j\le K.
	\]
	Since $b$ is a positive integer and $Kb\le w$, all these
	$2(K+1)$ expressions belong to $\{0,\ldots,w\}$.
	
	Consequently, the number $u$ of distinct subset sums outside
	$\{0,\ldots,w\}$ satisfies
	\[
	u\le (K+1)(2^r-2)
	=(K+1)(2^{c-K}-2).
	\]
	Thus the assumed index bound implies $i_X\ge u+1$.
	The conclusion follows from Theorem~\ref{thm:hilbert55}.
\end{proof}

\subsection*{A second global criterion: bounded roots}
The index criterion counts distinct exponents and is particularly effective in small codimension or when several normal degrees coincide. To treat larger codimension without an exponential index requirement, we instead bound root moduli and use the integral traces of Lemma~\ref{lem:skeletal-K}. The following criterion uses the vanishing of small integral traces, as in the proof of De Concini--Reichstein \cite[Proposition 3.1 and Lemma 3.2]{DCR}, who treat distinct unit-modulus roots of the Chern polynomial of a bundle on projective space. Their proof first bounds translated binomial traces by a number less than one, and then uses trace identities in a semisimple algebra. We retain this small-integral-trace mechanism, but formulate it for a multiset of complex numbers with multiplicities, an arbitrary integral center, and separate bounds for real and nonreal roots. The consecutive high-order traces used below allow a Vandermonde argument with positive multiplicities in place of the distinct-root hypothesis; the available trace precision is explicitly quantified.

\begin{lemma}\label{lem:translated-disk}
Let $R\ge1$ be an integer, $A\in\ZZ$, and let $\alpha_1,\ldots,\alpha_c$ be complex numbers, with $c\le4R$. Assume that each nonreal root satisfies $|\alpha_i-A|\le R$, and that each real root satisfies $|\alpha_i-A|\le2R$. Suppose that
\[
 \sum_i\binom{\alpha_i}{j}\in\ZZ\qquad(0\le j\le4R+c).
\]
Then every $\alpha_i$ is an integer.
\end{lemma}
\begin{proof}
	The idea is to use the root bounds to show that sufficiently
	high-order integral binomial traces have absolute value less
	than one. Their vanishing then forces all roots to be integers
	by a Vandermonde argument.
	
	\smallskip
	\noindent\emph{Step 1: Bounds for nonreal roots.}
	An integral translation preserves binomial-trace integrality,
	since multiplication by $(1+t)^a$, for any $a\in\ZZ$, preserves
	the integrality of the truncated series. Put
	\[
	z_i=\alpha_i-A,\qquad x_i=2R+z_i,\qquad k_0=4R+1.
	\]
	Thus the shifted traces $\sum_i\binom{x_i}{k}$ are integers
	through order $4R+c$.
	
	For a nonreal root, we have $|z_i|\le R$. Using
	\[
	\binom{2R+z_i}{4R+1}
	=\frac{z_i\prod_{j=1}^{2R}(z_i^2-j^2)}{(4R+1)!},
	\]
	we obtain
	\[
	\left|\binom{x_i}{k_0}\right|
	\le B_R:=
	\frac{R\prod_{j=1}^{2R}(R^2+j^2)}{(4R+1)!}.
	\]
	Moreover, for $k\ge k_0$, the binomial recurrence
	\[
	\binom{x_i}{k+1}
	=\frac{x_i-k}{k+1}\binom{x_i}{k}
	\]
	has a multiplier of modulus at most
	$(k-R)/(k+1)<1$. Hence the same bound holds for every
	$k\ge k_0$.
	
	We claim that $4RB_R<1$. For $R=1$, this follows directly
	from $B_1=1/12$. Suppose that $R\ge2$. Splitting the product
	at $j=R$ and applying AM--GM to each block gives
	\begin{align*}
		\prod_{j=1}^{2R}(R^2+j^2)
		&\le
		\left[
		\left(\frac43R^2+\frac R2+\frac16\right)
		\left(\frac{10}3R^2+\frac{3R}2+\frac16\right)
		\right]^R\\
		&\le R^{4R}\left(\frac{40}{9}\right)^R
		\exp\left(\frac{33}{40}+\frac{7}{40R}\right),
	\end{align*}
	where the second inequality follows from $1+u\le e^u$.
	Combining this with Stirling's lower bound
	\[
	(4R)!\ge\sqrt{8\pi R}(4R/e)^{4R},
	\]
	we obtain
	\[
	4RB_R<
	\sqrt{\frac{R}{8\pi}}
	\exp\left(\frac{33}{40}+\frac{7}{40R}\right)
	\left(\frac{5e^4}{288}\right)^R.
	\]
	Using the elementary estimate $e<87/32$ and $R\ge2$, we have
	\[
	\exp\left(\frac{33}{40}+\frac{7}{40R}\right)
	\le e^{73/80}
	<\frac{87/32}{1+7/80}=\frac52,
	\qquad
	\frac{5e^4}{288}<\frac{19}{20}.
	\]
	Therefore,
	\[
	4RB_R<
	\frac{5}{2\sqrt{8\pi}}\sqrt R\,e^{-R/20}.
	\]
	Since the maximum of $\sqrt R\,e^{-R/20}$ over positive
	real $R$ is $\sqrt{10/e}$, it follows that
	\[
	4RB_R<\sqrt{\frac{125}{16\pi e}}<1.
	\]
	Consequently, every nonreal root satisfies
	\[
	\left|\binom{x_i}{k}\right|<\frac1{4R}
	\qquad(k\ge k_0).
	\]
	
	\smallskip
	\noindent\emph{Step 2: Bounds for real roots and vanishing of traces.}
	For a real root, we have $x_i\in[0,4R]$. If $x_i$ is an
	integer, then $\binom{x_i}{k}=0$ for every $k\ge k_0$.
	Otherwise, put $j=\lfloor x_i\rfloor$. Bounding the factors
	in the falling factorial separately on either side of $x_i$
	gives
	\[
	\left|\binom{x_i}{4R+1}\right|
	\le\frac{(j+1)!(4R-j)!}{(4R+1)!}
	=\binom{4R+1}{j+1}^{-1}
	\le\frac1{4R+1}<\frac1{4R}.
	\]
	For $k\ge k_0$, the binomial recurrence has a multiplier
	of modulus at most $k/(k+1)<1$. Thus the same bound holds
	for every $k\ge k_0$.
	
	Combining the real and nonreal cases, we obtain
	\[
	\left|\sum_{i=1}^c\binom{x_i}{k}\right|
	<\frac{c}{4R}\le1
	\qquad(k_0\le k\le4R+c).
	\]
	Since these traces are integers, they must vanish:
	\[
	\sum_{i=1}^c\binom{x_i}{k}=0
	\qquad(k_0\le k\le4R+c).
	\]
	
	\smallskip
	\noindent\emph{Step 3: Integrality via Vandermonde invertibility.}
	Suppose that some shifted roots are nonintegral. Denote
	the distinct nonintegral values by $\beta_1,\ldots,\beta_v$,
	with positive multiplicities $m_1,\ldots,m_v$.
	Since the integral roots contribute zero to the above traces,
	we have
	\[
	\sum_{i=1}^v m_i\binom{\beta_i}{k_0+h}=0
	\qquad(0\le h<v),
	\]
	where $v\le c$ ensures that all these orders are within the
	available trace range.
	
	Multiplying the equation indexed by $h$ by
	$(k_0+h)!/k_0!$ gives
	\[
	\sum_{i=1}^v
	m_i\binom{\beta_i}{k_0}
	(\beta_i-k_0)_{\underline h}=0
	\qquad(0\le h<v).
	\]
	The polynomials $(z-k_0)_{\underline h}$ are monic of
	consecutive degrees $0,\ldots,v-1$. Since the $\beta_i$
	are distinct, their evaluation matrix is invertible by
	the Vandermonde determinant. Hence
	\[
	m_i\binom{\beta_i}{k_0}=0
	\qquad(1\le i\le v).
	\]
	This is impossible, since $m_i>0$ and $\beta_i$ is
	nonintegral. Therefore all the shifted roots $x_i$ are
	integers. As $\alpha_i=x_i-2R+A$, every $\alpha_i$ is
	an integer, as required.
\end{proof}

\begin{corollary}\label{cor:disk}
In the setup of Lemma~\ref{lem:pf}, if the roots lie in an integer-centered disk of integer radius $R\ge\lceil c/4\rceil$ and $n\ge8R+3c$, then $X$ is a numerical complete intersection. In particular one may use the zero-centered radius $R=\max\{s,\lceil c/4\rceil\}$. Under the same dimension condition, the mixed real--nonreal criterion holds whenever
\begin{equation}\label{eq:hybrid127}
 R\ge\max\left\{\left\lceil\frac{s}{2}\right\rceil,\left\lceil\left(\sum_{j=0}^c a_j^2\right)^{1/4}\right\rceil,\left\lceil\frac c4\right\rceil\right\},\qquad R\in\ZZ.
\end{equation}
In particular the weaker choice with $\lceil\sqrt d\rceil$ in place of the fourth-root term is valid. If $a_j\ge L$ for $1\le j\le c$, where $L\ge1$, then one may replace $\sum_j a_j^2$ in \eqref{eq:hybrid127} by
\begin{equation}\label{eq:squares131}
 U(c,d,L)=1+\bigl(d-1-(c-1)L\bigr)^2+(c-1)L^2.
\end{equation}
\end{corollary}
\begin{proof}
	We first consider the ordinary disk criterion. The dimension
	condition $n\ge8R+3c$ ensures that
	\[
	m=\left\lfloor\frac{n-c}{2}\right\rfloor\ge4R+c.
	\]
	Thus Lemma~\ref{lem:skeletal-K} supplies the required integral
	binomial traces, and Lemma~\ref{lem:translated-disk} implies
	that every $\alpha_i$ is an integer. The zero-centered choice
	follows from the root bound \eqref{eq:origin-disk}.
	
	For the mixed criterion, the key observation is that nonreal
	roots admit a stronger modulus bound because they occur in
	complex conjugate pairs. We establish this using the classical
	bound of the Mahler measure by the coefficient $\ell^2$ norm.
	
	Write
	\[
	R_X(z)=\prod_{i=1}^c(z-\alpha_i)
	=\sum_{j=0}^c(-1)^ja_jz^{c-j},
	\]
	and define
	\[
	Q(z)=\prod_{|\alpha_i|\ge1}(z-\alpha_i)
	\prod_{|\alpha_i|<1}(1-\overline{\alpha_i}z).
	\]
	Since
	\[
	|z-\alpha|=|1-\overline{\alpha}z|
	\qquad(|z|=1),
	\]
	we have $|Q(z)|=|R_X(z)|$ on the unit circle.
	By Cauchy--Schwarz and the orthogonality of the monomials,
	\begin{align*}
		\left(\prod_{i=1}^c\max\{1,|\alpha_i|\}\right)^2
		&=|Q(0)|^2\\
		&\le\frac1{2\pi}\int_0^{2\pi}
		|Q(e^{\sqrt{-1}\theta})|^2\,d\theta\\
		&=\frac1{2\pi}\int_0^{2\pi}
		|R_X(e^{\sqrt{-1}\theta})|^2\,d\theta\\
		&=\sum_{j=0}^c a_j^2.
	\end{align*}
	Here the first inequality uses the fact that $Q(0)$ is
	the average of $Q$ on the unit circle.
	
	Since $R_X$ has integral coefficients, every nonreal root
	occurs together with its complex conjugate. Consequently,
	\[
	|\alpha_i|^4\le\sum_{j=0}^c a_j^2
	\qquad(\alpha_i\notin\mathbb{R}).
	\]
	This also holds when $|\alpha_i|<1$, since $a_0=1$.
	On the other hand, every real root satisfies
	$|\alpha_i|\le s$ by \eqref{eq:origin-disk}.
	Thus the choice of $R$ in \eqref{eq:hybrid127} guarantees
	\[
	|\alpha_i|\le
	\begin{cases}
		R,&\alpha_i\notin\mathbb{R},\\
		2R,&\alpha_i\in\mathbb{R}.
	\end{cases}
	\]
	These are precisely the mixed disk hypotheses of
	Lemma~\ref{lem:translated-disk}, with center zero.
	Since
	\[
	\sum_{j=0}^c a_j^2
	\le\left(\sum_{j=0}^c a_j\right)^2=d^2,
	\]
	the weaker choice involving $\lceil\sqrt d\rceil$ also follows.
	
	Finally, suppose that $a_j\ge L$ for $1\le j\le c$.
	Write $a_j=L+x_j$, where $x_j\ge0$. Then
	\[
	\sum_{j=1}^c x_j=d-1-cL.
	\]
	Using $\sum_jx_j^2\le(\sum_jx_j)^2$, we obtain
	\begin{align*}
		\sum_{j=0}^c a_j^2
		&=1+cL^2+2L\sum_{j=1}^c x_j+\sum_{j=1}^c x_j^2\\
		&\le1+cL^2+2L(d-1-cL)+(d-1-cL)^2\\
		&=1+\bigl(d-1-(c-1)L\bigr)^2+(c-1)L^2.
	\end{align*}
	This proves the refined bound \eqref{eq:squares131}.
	
	In each case, Lemma~\ref{lem:translated-disk} forces all
	the formal roots $\alpha_i$ to be integers. The positivity
	of the coefficients of $P(t)$ excludes negative integral
	roots, while $a_c>0$ excludes zero roots. Hence
	$\alpha_i\ge1$ and $b_i=1+\alpha_i\ge2$ for every $i$.
	Therefore $X$ is a numerical complete intersection.
\end{proof}

\begin{lemma}\label{lem:finite-reduction}
Assume \eqref{eq:reduce}, and suppose that the index criterion of Theorem~\ref{thm:hilbert55} with $i_X\ge2^c-1$ and both of the following coarse disk criteria, evaluated with the sufficient condition $n\ge8R+3c$, fail: the ordinary radius $\max\{s,\lceil c/4\rceil\}$ and the mixed radius $\max\{\lceil s/2\rceil,\lceil\sqrt d\rceil,\lceil c/4\rceil\}$. Set $s=a_1$. Then $3\le c\le14$, $d\le127$, and the necessary degree bounds simplify to
\begin{equation}\label{eq:direct-residual}
 \max\{3c+2,\lceil c^2/2\rceil+2,c(s-1)+2\}
 \le d\le\min\{2^c+s-4,8s+3c-2\}.
\end{equation}
\end{lemma}
\begin{proof}
	We first bound the codimension and then use the mixed disk
	criterion to obtain the required degree bound.
	
	\smallskip
	\noindent\emph{Step 1: Bounding the codimension.}
	By Lemma~\ref{lem:quadbudget130}, we have $s\ge4$.
	Put $R=\max\{s,\lceil c/4\rceil\}$. Since the index criterion
	and the ordinary disk criterion both fail, and $n\ge d+1$,
	we obtain
	\[
	d\le2^c+s-4,\qquad d\le8R+3c-2.
	\]
	On the other hand, \eqref{eq:reduce} and
	Lemma~\ref{lem:index} give
	\[
	d\ge\max\left\{3c+2,\left\lceil\frac{c^2}{2}\right\rceil+2,
	c(s-1)+2\right\}.
	\]
	
	Suppose that $R>s$. Since $s\ge4$, we have $c\ge17$.
	Moreover, $R=\lceil c/4\rceil\le(c+3)/4$, and hence
	\[
	d\le8R+3c-2\le5c+4<\frac{c^2}{2}+2,
	\]
	a contradiction. Therefore $R=s$, proving
	\eqref{eq:direct-residual}.
	
	Combining the genus bound $s\le(d+c-2)/c$ with
	$d\le8s+3c-2$, we obtain
	\[
	(c-8)d\le3c^2+6c-16.
	\]
	If $c>8$, substituting the lower bound $d\ge c^2/2+2$
	and simplifying gives
	\[
	\frac{c^2}{2}-7c-4\le0.
	\]
	This excludes $c\ge15$. Consequently, $3\le c\le14$.
	
	\smallskip
	\noindent\emph{Step 2: Bounding the degree.}
	We first dispose of the extreme codimensions.
	For $3\le c\le4$, comparing
	$c(s-1)+2\le d$ with $d\le2^c+s-4$ gives
	\[
	s\le\left\lfloor\frac{2^c+c-6}{c-1}\right\rfloor\le4,
	\]
	and hence $d\le16$.
	
	For $12\le c\le14$, comparing $c(s-1)+2\le d$ with
	$d\le8s+3c-2$ yields
	\[
	(c-8)s\le4c-4.
	\]
	Thus $s\le11,9,8$ for $c=12,13,14$, respectively.
	Substituting these bounds into $d\le8s+3c-2$ gives
	$d\le122$ in all three cases.
	
	It remains to consider $5\le c\le11$. Suppose that
	$d\ge128$. We claim that
	\begin{equation}\label{eq:hybrid-budget127}
		d+1\ge8\max\left\{
		\left\lceil\frac{s}{2}\right\rceil,
		\left\lceil\sqrt d\right\rceil,
		\left\lceil\frac c4\right\rceil
		\right\}+3c.
	\end{equation}
	We verify the three terms separately.
	
	First, since $3c\le33$, it suffices to show that
	\[
	d+1\ge8\lceil\sqrt d\rceil+33.
	\]
	For $128\le d\le144$, this follows from
	$129=8\cdot12+33$. Otherwise, putting
	$u=\lceil\sqrt d\rceil\ge13$, we have
	\[
	d+1\ge(u-1)^2+2\ge8u+33.
	\]
	
	Second, the genus bound gives
	\[
	8\left\lceil\frac{s}{2}\right\rceil+3c
	\le4s+4+3c
	\le\frac{4d}{c}+8+3c
	\le d+1.
	\]
	To verify the last inequality, it suffices to take $d=128$,
	since its margin increases with $d$ for $c\ge5$.
	The function $512/c+8+3c$ is convex on $[5,11]$,
	and its values at both endpoints are less than $129$.
	The inequality therefore holds throughout this interval.
	
	Finally, since $c\le11$, we have
	\[
	8\left\lceil\frac c4\right\rceil+3c
	\le57<d+1.
	\]
	This proves \eqref{eq:hybrid-budget127}.
	
	Since $n\ge d+1$, the mixed disk criterion now applies,
	contrary to our assumption that it fails. Hence $d\le127$.
	Together with Step~1, this proves the asserted bounds.
\end{proof}

\section{Prime-local integrality and mixed symmetric divisibility}\label{sec:rootwise119}
The global criteria bound the possible counterexamples but do not by themselves settle every remaining degree. This section extracts congruences for the Chern coefficients and the derivatives of the root polynomial at $1$. Simultaneous vanishing of the initial divided derivatives gives roots $\alpha_i=1$ of the corresponding multiplicity, or equivalently repeated quadratic normal degrees $b_i=2$, to which Corollary~\ref{cor:repeat131} applies.
\begin{lemma}\label{lem:local-rr118}
Retain the hypotheses of Lemma~\ref{lem:binomint}. Let $W$ be an algebraic virtual bundle on $X$ whose Chern character has scalar coefficients, written $\ch(W)=C_W(H)$ in rational cohomology. If a prime $p$ does not divide $d$, then
\[
 C_W(\log(1+t))\in\ZZ_p[t]/(t^{n+1}).
\]
Here $\ZZ_p$ denotes the ring of $p$-adic integers. At every prime the corresponding assertion through order $m=\lfloor(n-c)/2\rfloor$ holds with integral coefficients by Lemma~\ref{lem:skeletal-K}.
\end{lemma}
\begin{proof}
	The key idea is to express the truncated line character of
	$W$ as a quotient of two integral power series whose
	denominator has constant term $d$.
	
	Let $P_W(v)=\chi(X,W(v))$ be the Hilbert polynomial of $W$,
	and define
	\[
	h_W(q)=(1-q)^{n+1}\sum_{v\ge0}P_W(v)q^v.
	\]
	Since $P_W$ is an integer-valued polynomial of degree at
	most $n$, we have $h_W(q)\in\ZZ[q]$ and $\deg h_W\le n$.
	Indeed, for $j\ge n+1$, the coefficient of $q^j$ is the
	full $(n+1)$st backward difference of $P_W$ at $j$, which
	vanishes. Writing $h_W(q)=\sum_{j=0}^n h_{W,j}q^j$ and
	comparing coefficients for sufficiently large $v$, we obtain
	the polynomial identity
	\[
	P_W(v)=\sum_{j=0}^n h_{W,j}\binom{v+n-j}{n}.
	\]
	
	We now apply the Riemann--Roch argument of
	Lemma~\ref{lem:binomint}, with the additional Chern character
	factor $C_W(x)$. Putting $\Theta(x)=x/(1-e^{-x})$, we obtain
	the two expressions
	\begin{align*}
		P_W(v)
		&=[x^n]e^{vx}\Theta(x)^{n+1}
		h(e^{-x})C_W(x)\\
		&=[x^n]e^{vx}\Theta(x)^{n+1}h_W(e^{-x}),
	\end{align*}
	where the first equality uses the truncated Hilbert-character
	identity of Lemma~\ref{lem:binomint}.
	Comparing coefficients of the powers of $v$ and using
	$\Theta(0)=1$, we conclude that
	\[
	h_W(e^{-x})\equiv h(e^{-x})C_W(x)
	\pmod{x^{n+1}}.
	\]
	
	Substituting $x=\log(1+t)$ gives
	\[
	h_W((1+t)^{-1})
	\equiv h((1+t)^{-1})C_W(\log(1+t))
	\pmod{t^{n+1}}.
	\]
	Both $h_W((1+t)^{-1})$ and $h((1+t)^{-1})$ have integral
	Taylor coefficients. Moreover, the constant term of the
	latter is $h(1)=d$. Since $p\nmid d$, this constant term
	is a unit in $\ZZ_p$. Hence $h((1+t)^{-1})$ is invertible
	in the truncated power series ring over $\ZZ_p$, and
	\[
	C_W(\log(1+t))
	\equiv
	\frac{h_W((1+t)^{-1})}{h((1+t)^{-1})}
	\pmod{t^{n+1}}.
	\]
	It follows that
	\[
	C_W(\log(1+t))\in\ZZ_p[t]/(t^{n+1}),
	\]
	as required.
	
	Finally, the integral assertion through degree
	$m=\lfloor(n-c)/2\rfloor$, valid at every prime, follows
	directly from Lemma~\ref{lem:skeletal-K} applied to the
	underlying virtual topological bundle of $W$.
\end{proof}

\begin{lemma}\label{lem:power119}
Retain the hypotheses of Lemma~\ref{lem:local-rr118}. For a prime $p$ let $v=v_p(d)$ be the $p$-adic valuation of $d$ and
\[
 M_p^*=\max\left\{\left\lfloor\frac{n-c}{2}\right\rfloor,\left\lfloor\frac{n}{v+1}\right\rfloor\right\}.
\]
Then for every virtual algebraic bundle with scalar Chern character the line character $C_W(\log(1+t))$ is $p$-integral through degree $M_p^*$. This remains true in the localized Grothendieck ring of algebraic vector bundles $K^0(X)\otimes\ZZ_{(p)}$. In particular $M_p^*=n$ if $p\nmid d$ and $M_p^*=\lfloor n/2\rfloor$ if $v_p(d)=1$.
\end{lemma}
\begin{proof}
	The assertion through degree $m=\lfloor(n-c)/2\rfloor$
	follows from Lemma~\ref{lem:skeletal-K} by localization at $p$.
	To extend this range, we use tensor powers to amplify the
	denominator of any non-$p$-integral coefficient and derive
	a contradiction with Riemann--Roch integrality.
	
	The argument in Lemma~\ref{lem:local-rr118} gives
	\[
	h((1+t)^{-1})C_B(\log(1+t))
	\in\ZZ_{(p)}[[t]]/(t^{n+1}),
	\qquad h(1)=d,
	\]
	for every localized virtual class $B$ with scalar Chern
	character. This remains valid after localization because
	Euler characteristics are additive. Moreover, classes with
	scalar Chern character form a subring, by the additivity
	and multiplicativity of the Chern character.
	
	Write
	\[
	C_W(\log(1+t))=\sum_{j=0}^n u_jt^j
	\pmod{t^{n+1}}.
	\]
	Suppose, to the contrary, that $u_k$ is the first
	non-$p$-integral coefficient, with
	\[
	k\le\left\lfloor\frac{n}{v+1}\right\rfloor,
	\qquad v=v_p(d).
	\]
	Since $u_0$ is the virtual rank of $W$, it is $p$-integral,
	and hence $k\ge1$.
	
	We eliminate all coefficients of degree less than $k$ by
	considering the localized virtual class
	\[
	B=W-\sum_{j=0}^{k-1}
	u_j\bigl([\OO_X(1)]-1\bigr)^j.
	\]
	This class is well defined because $u_j\in\ZZ_{(p)}$ for
	$j<k$. Since the line character of $[\OO_X(1)]-1$ is $t$,
	we obtain
	\[
	C_B(\log(1+t))\equiv u_kt^k\pmod{t^{k+1}}.
	\]
	
	By multiplicativity, the $(v+1)$st tensor power of $B$
	has line character
	\[
	C_{B^{\otimes(v+1)}}(\log(1+t))
	\equiv u_k^{v+1}t^{k(v+1)}
	\pmod{t^{k(v+1)+1}}.
	\]
	As $k(v+1)\le n$, we may apply the Riemann--Roch integrality
	identity to this class and compare the coefficient of
	$t^{k(v+1)}$. Since $h(1)=d$, this gives
	\[
	du_k^{v+1}\in\ZZ_{(p)}.
	\]
	However, $u_k$ is not $p$-integral, so $v_p(u_k)\le-1$.
	Consequently,
	\[
	v_p(du_k^{v+1})
	=v+(v+1)v_p(u_k)
	\le v-(v+1)=-1,
	\]
	a contradiction.
	
	Therefore the line character is $p$-integral through degree
	$\lfloor n/(v+1)\rfloor$. Combining this with the range
	provided by Lemma~\ref{lem:skeletal-K}, we obtain the
	asserted precision
	\[
	M_p^*=
	\max\left\{
	\left\lfloor\frac{n-c}{2}\right\rfloor,
	\left\lfloor\frac{n}{v+1}\right\rfloor
	\right\}.
	\]
	The argument takes place entirely in the localized
	Grothendieck ring and requires no positivity or
	actual-bundle assumption on $B$.
\end{proof}

\smallskip
The next lemma packages the integrality needed for the mixed coefficient tests. The binomial basis of integer-valued polynomials and closure under binomial operations are classical (for the surrounding binomial-ring and $\lambda$-ring theory, see \cite{Elliott}). Here the precise issue is whether traces known only through a finite degree control symmetric integer-valued polynomials of that same total degree. We give the weighted-truncation proof explicitly, so the local precision in each subsequent application can be checked without any infinite-precision assumption.
\begin{lemma}\label{lem:mixed124}
Let $\gamma_1,\ldots,\gamma_r$ be an algebraic-integer multiset with monic polynomial in $\ZZ[z]$, let $p$ be a prime, and let $M\ge0$. The following are equivalent:
\begin{align*}
 &\sum_i\binom{\gamma_i}{j}\in\ZZ_p\quad(0\le j\le M);\\
 &F(\gamma_1,\ldots,\gamma_r)\in\ZZ_p
 \quad\text{for every symmetric }F\in\QQ[z_1,\ldots,z_r]\text{ of total degree }\le M\\[-2pt]
 &\hspace{40mm}\text{that is integer-valued on }\ZZ^r.
\end{align*}
In particular, if the first condition holds and $F_1,\ldots,F_v\in\QQ[z]$ are integer-valued on $\ZZ$, of positive degrees $k_1,\ldots,k_v$, then for nonnegative integers $e_1,\ldots,e_v$ with $\sum_l k_l e_l\le M$ one has
\begin{equation}\label{eq:mixed124}
 [T_1^{e_1}\cdots T_v^{e_v}]
 \prod_{i=1}^r\left(1+\sum_{l=1}^v T_l F_l(\gamma_i)\right)\in\ZZ_p.
\end{equation}
\end{lemma}
\begin{proof}
	We first show that the integral binomial traces determine
	all polynomial traces through degree $M$. We then use this
	fact to establish the mixed integrality assertion and,
	finally, the integrality of symmetric integer-valued
	polynomials.
	
	\smallskip
	\noindent\emph{Step 1: Interpolation of polynomial traces.}
	Write $\tau(G)=\sum_iG(\gamma_i)$. By hypothesis, the truncated
	series $\sum_i(1+t)^{\gamma_i}$ has $p$-integral coefficients.
	Since the polynomials $(1+t)^a$, $0\le a\le M$, form an integral
	basis of the truncated polynomial ring, we may write
	\[
	\sum_i(1+t)^{\gamma_i}
	\equiv\sum_{a=0}^M z_a(1+t)^a
	\pmod{t^{M+1}},
	\qquad z_a\in\ZZ_p\cap\QQ.
	\]
	Indeed, the corresponding change-of-basis matrix is integral
	triangular with diagonal entries one.
	
	Comparing coefficients of $t^j$ gives
	\[
	\sum_i\binom{\gamma_i}{j}
	=\sum_{a=0}^M z_a\binom{a}{j}
	\qquad(0\le j\le M).
	\]
	Since the binomial polynomials $\binom{z}{j}$, $0\le j\le M$,
	form a basis of the rational polynomials of degree at most
	$M$, it follows that
	\begin{equation}\label{eq:trace-interpolation129}
		\tau(G)=\sum_{a=0}^M z_aG(a)
		\qquad(G\in\QQ[z],\ \deg G\le M).
	\end{equation}
	
	\smallskip
	\noindent\emph{Step 2: Mixed symmetric integrality.}
	Assign weight $k_l=\deg F_l$ to each variable $T_l$, so that
	the weight of a monomial $\prod_lT_l^{e_l}$ is $\sum_lk_le_l$.
	We work over a splitting field of the polynomial of the
	$\gamma_i$, modulo all monomials of weight greater than $M$.
	Since all variables have positive weights, the ideal of
	positive-weight elements is nilpotent in this quotient ring.
	Thus the formal logarithm and exponential are finite operations.
	
	Consider the formal product
	\[
	\Phi(\boldsymbol T)
	=\prod_{i=1}^r
	\left(1+\sum_lT_lF_l(\gamma_i)\right).
	\]
	Taking its formal logarithm gives
	\[
	\log\Phi(\boldsymbol T)
	=\sum_{i=1}^r
	\log\left(1+\sum_lT_lF_l(\gamma_i)\right).
	\]
	For any monomial $\prod_lT_l^{e_l}$ of weight at most $M$,
	its coefficient in this logarithm is a rational multiple
	of the trace
	\[
	\tau\left(\prod_l F_l^{e_l}\right).
	\]
	The polynomial inside the trace has degree
	$\sum_lk_le_l\le M$. Hence we may apply
	\eqref{eq:trace-interpolation129} to obtain
	\[
	\log\Phi(\boldsymbol T)
	\equiv
	\sum_{a=0}^M z_a
	\log\left(1+\sum_lT_lF_l(a)\right).
	\]
	Both sides have rational coefficients by Galois invariance.
	Exponentiating in the weighted truncated ring yields
	\[
	\Phi(\boldsymbol T)
	\equiv
	\prod_{a=0}^M
	\left(1+\sum_lT_lF_l(a)\right)^{z_a}.
	\]
	
	Since each $F_l$ is integer-valued, we have $F_l(a)\in\ZZ$.
	Moreover, $z_a\in\ZZ_p$ implies
	\[
	\binom{z_a}{j}\in\ZZ_p\qquad(j\ge0),
	\]
	by continuity of the binomial polynomials and the density
	of the nonnegative integers in $\ZZ_p$.
	
	The formal binomial expansion therefore shows that the
	product on the right has $p$-integral coefficients.
	Consequently,
	\[
	\left[\prod_lT_l^{e_l}\right]\Phi(\boldsymbol T)
	\in\ZZ_p
	\qquad\text{whenever}\qquad
	\sum_lk_le_l\le M.
	\]
	This proves \eqref{eq:mixed124}. The weighted truncation
	ensures that only polynomial traces of degree at most $M$
	are used. In particular, the argument requires neither
	integrality of the individual roots nor convergence of
	$p$-adic logarithms.
	
	\smallskip
	\noindent\emph{Step 3: Symmetric integer-valued polynomials.}
	Let $F\in\QQ[z_1,\ldots,z_r]$ be symmetric, integer-valued
	on $\ZZ^r$, and of total degree at most $M$.
	Its multivariate Newton expansion is
	\[
	F(z_1,\ldots,z_r)
	=\sum_{|\boldsymbol a|\le M}
	c_{\boldsymbol a}\prod_{i=1}^r\binom{z_i}{a_i},
	\qquad c_{\boldsymbol a}\in\ZZ,
	\]
	where $|\boldsymbol a|=\sum_i a_i$.
	The integrality of the coefficients follows from their
	expression as iterated forward differences at the origin.
	
	By uniqueness of the expansion and symmetry of $F$,
	the coefficients $c_{\boldsymbol a}$ are constant on
	permutation orbits of $\boldsymbol a$. Thus $F$ is an
	integral linear combination of the corresponding orbit sums.
	
	Fix such an orbit, and let $e_l$ be the multiplicity of
	the positive integer $l$ among the entries of
	$\boldsymbol a$. Taking
	\[
	F_l(z)=\binom{z}{l}
	\]
	for the distinct positive entries $l$, the corresponding
	orbit sum evaluated at $(\gamma_1,\ldots,\gamma_r)$ is
	precisely the coefficient
	\[
	\left[\prod_lT_l^{e_l}\right]
	\prod_{i=1}^r
	\left(1+\sum_lT_l\binom{\gamma_i}{l}\right).
	\]
	Indeed, each distinct permutation of $\boldsymbol a$
	contributes exactly one term. Since
	\[
	\sum_lle_l=|\boldsymbol a|\le M,
	\]
	Step~2 shows that this coefficient is $p$-integral.
	The constant orbit is trivially integral. Hence
	\[
	F(\gamma_1,\ldots,\gamma_r)\in\ZZ_p.
	\]
	
	Conversely, taking the symmetric integer-valued polynomial
	\[
	F(z_1,\ldots,z_r)=\sum_{i=1}^r\binom{z_i}{j},
	\qquad 0\le j\le M,
	\]
	recovers the integrality of the binomial traces.
	This proves the asserted equivalence.
\end{proof}

\begin{corollary}\label{cor:direct124}
For the geometric roots $\alpha_i$, use $M_p=M_p^*$ from Lemma~\ref{lem:power119}; equivalently any valid prime-local trace precision may be used. Put $A=a_c$, $R(z)=\prod_i(z-\alpha_i)$ and $R_j=R^{(j)}(1)/j!$. Then
\begin{align}
 M_2\ge c+j&\ \Longrightarrow\ 2^j\mid d a_j &&(0\le j\le c),\label{eq:coeff124}\\
 M_2\ge2c-j&\ \Longrightarrow\ 2^{c-j}\mid A R_j &&(0\le j\le c),\label{eq:deriv2-124}\\
 M_3\ge3c-j&\ \Longrightarrow\ 3^{c-j}\mid A d R_j &&(0\le j\le c).\label{eq:deriv3-124}
\end{align}
In particular if $M_2\ge2c$ and $v=v_2(d)$, then $2^{\max(0,j-v)}\mid a_j$ for every $j$. For $v\le c$ this gives
\begin{equation}\label{eq:parity119}
 d\ge v+2^{c-v+1}-1.
\end{equation}
If $M_2\ge2c$ and $M_3\ge3c$, then
\begin{equation}\label{eq:combined121}
 2^{c-j}3^{\max(0,c-j-v_3(d))}\mid A R_j\qquad(0\le j<c).
\end{equation}
The $3$-primary divisibility $3^{\max(0,c-j-v_3(d))}\mid A R_j$ requires only $M_3\ge3c$.
\end{corollary}
\begin{proof}
	The idea is to choose suitable integer-valued polynomials
	so that the mixed coefficients in Lemma~\ref{lem:mixed124}
	recover the desired Chern coefficients and divided derivatives,
	with explicit powers of $2$ or $3$ in their denominators.
	
	For $0\le j\le c$, consider the following choices:
	\[
	\begin{array}{c|c|c|c}
		p&F_1(z)&F_2(z)&(e_1,e_2)\\\hline
		2&1+z&z(1+z)/2&(c-j,j)\\
		2&z&z(1-z)/2&(j,c-j)\\
		3&z(1+z)&z(1-z)(1+z)/3&(j,c-j)
	\end{array}
	\]
	All these polynomials are integer-valued, since a product
	of two consecutive integers is divisible by $2$, and a
	product of three consecutive integers is divisible by $3$.
	
	In each case, we consider the coefficient
	\[
	[T_1^{e_1}T_2^{e_2}]
	\prod_{i=1}^c
	\bigl(1+T_1F_1(\alpha_i)+T_2F_2(\alpha_i)\bigr).
	\]
	Since $e_1+e_2=c$, every term contributing to this coefficient
	selects a nonconstant term from each of the $c$ factors.
	
	Recall that
	\[
	d=\prod_{i=1}^c(1+\alpha_i),\qquad
	A=\prod_{i=1}^c\alpha_i.
	\]
	Moreover, by the definitions of $a_j$ and $R_j$, we have
	\[
	a_j=\sum_{|J|=j}\prod_{i\in J}\alpha_i,\qquad
	R_j=\sum_{|J|=c-j}\prod_{i\in J}(1-\alpha_i),
	\]
	where the sums range over subsets of $\{1,\ldots,c\}$.
	
	Factoring out the common product $d$, $A$, or $Ad$,
	respectively, we obtain the following coefficients and
	their corresponding weights:
	\[
	\begin{array}{c|c|c}
		p&\text{Coefficient}&\text{Weight}\\\hline
		2&da_j/2^j&c+j\\
		2&AR_j/2^{c-j}&2c-j\\
		3&AdR_j/3^{c-j}&3c-j
	\end{array}
	\]
	Here the weight is $e_1\deg F_1+e_2\deg F_2$.
	
	Whenever the available prime-local precision is at least
	the corresponding weight, Lemma~\ref{lem:mixed124} ensures
	that the coefficient is $p$-integral. Since the numerators
	are integers, we obtain
	\[
	\begin{aligned}
		M_2\ge c+j   &\implies 2^j\mid da_j,\\
		M_2\ge 2c-j  &\implies 2^{c-j}\mid AR_j,\\
		M_3\ge 3c-j  &\implies 3^{c-j}\mid AdR_j.
	\end{aligned}
	\]
	
	In particular, if $M_2\ge2c$ and $v=v_2(d)$, the first
	divisibility gives
	\[
	2^{\max\{0,j-v\}}\mid a_j
	\qquad(0\le j\le c).
	\]
	Similarly, if $M_2\ge2c$ and $M_3\ge3c$, removing the
	known $3$-adic valuation of $d$ and combining the two
	coprime divisibilities gives
	\[
	2^{c-j}3^{\max\{0,c-j-v_3(d)\}}\mid AR_j.
	\]
	The $3$-primary divisibility alone requires only $M_3\ge3c$.
	
	Finally, suppose that $M_2\ge2c$ and $v\le c$.
	Since all the Chern coefficients are positive integers,
	we have
	\[
	a_0=1,\qquad
	a_j\ge
	\begin{cases}
		1,&1\le j\le v,\\
		2^{j-v},&v<j\le c.
	\end{cases}
	\]
	Summing these lower bounds yields
	\[
	d=\sum_{j=0}^c a_j
	\ge 1+v+\sum_{j=v+1}^c2^{j-v}
	=v+2^{c-v+1}-1,
	\]
	which proves \eqref{eq:parity119}.
	
	All these divisibility conclusions follow from finite
	symmetric trace integrality, without any assumption on
	the individual $p$-adic roots.
\end{proof}

Corollary~\ref{cor:direct124} supplies the local divisibilities needed in Section~\ref{sec:endpoints120}. We now combine them with size bounds to force repeated integral roots.

\section{Completion of numerical rigidity}\label{sec:endpoints120}
We now work throughout in the range \eqref{eq:reduce}. If any of the global criteria of Lemma~\ref{lem:finite-reduction} applies, numerical splitting already follows. Otherwise $3\le c\le14$, $d\le127$, and \eqref{eq:direct-residual} holds. We treat degrees not divisible by four first, then the residual codimensions at least seven, and finally codimensions four through six.

The purpose of the local divisibilities is to force integer quantities to vanish. Positivity and log-concavity bound $A|R(1)|$ and $A|R'(1)|$, while the divisibility tests require a nonzero value to be much larger. Their vanishing produces normal degrees equal to two. Each such repeated integral degree reduces the number of possible subset sums, so Corollary~\ref{cor:repeat131} applies even when the original index criterion does not. The next two elementary estimates provide the required size bounds.

\begin{lemma}\label{lem:two-prime120}
If the positive coefficients $a_i$ are log-concave, then for coefficientwise upper bounds $a_i\le U_i$,
\begin{equation}\label{eq:unimodal-bound120}
 |R^{(j)}(1)/j!|\le\max_{0\le i\le c-j}\binom{c-i}{j}U_i.
\end{equation}
\end{lemma}
\begin{proof}
	Put
	\[
	b_i=a_i\binom{c-i}{j}\qquad(0\le i\le c-j).
	\]
	We first show that the sequence $(b_i)$ is log-concave.
	Indeed, the sequence $(a_i)$ is positive and log-concave,
	and the ratios of consecutive binomial factors are
	\[
	\frac{\binom{c-i-1}{j}}{\binom{c-i}{j}}
	=\frac{c-i-j}{c-i},
	\]
	which are nonincreasing in $i$. Hence $(b_i)$ is also
	positive and log-concave, and therefore unimodal.
	
	We use the elementary fact that the absolute value of
	the alternating sum of a nonnegative unimodal sequence
	is at most its largest term. To see this, let
	$0=t_0<t_1<\cdots<t_m$ be the distinct positive values
	of the sequence $(b_i)$, together with zero. Then
	\[
	b_i=\sum_{\ell=1}^m(t_\ell-t_{\ell-1})
	\mathbf{1}_{\{b_i\ge t_\ell\}}.
	\]
	By unimodality, each set $\{i:b_i\ge t_\ell\}$ is an
	interval of consecutive integers, whose alternating sum
	has absolute value at most one. Consequently,
	\[
	\left|\sum_{i=0}^{c-j}(-1)^ib_i\right|
	\le\sum_{\ell=1}^m(t_\ell-t_{\ell-1})
	=\max_{0\le i\le c-j}b_i.
	\]
	
	Applying this estimate to the divided derivative of $R$
	at $1$ and using $a_i\le U_i$, we obtain
	\[
	\left|\frac{R^{(j)}(1)}{j!}\right|
	=\left|\sum_{i=0}^{c-j}(-1)^ia_i\binom{c-i}{j}\right|
	\le\max_{0\le i\le c-j}
	\left\{U_i\binom{c-i}{j}\right\},
	\]
	as required.
\end{proof}

\begin{lemma}\label{lem:product121}
Let $a_0=1,a_1=s,a_2,\ldots,a_c=A$ be positive, log-concave coefficients, $c\ge2$, and put $d=\sum_{i=0}^c a_i$, $D=(d-1)/c$. Then
\begin{equation}\label{eq:product121}
 sA\le D^2,\qquad A a_i\le D^2(D/s)^{2(i-1)/(c-1)}\quad(1\le i\le c).
\end{equation}
Write $R(z)=\sum_{i=0}^c(-1)^i a_i z^{c-i}$ and $R_j=R^{(j)}(1)/j!$. If $c\ge5$, $s\ge4$ and $D/s\le2$, then
\begin{equation}\label{eq:weighted121}
 A|R_0|\le4D^2,\qquad A|R_1|\le\frac{9(c-1)}8D^2.
\end{equation}
\end{lemma}
\begin{proof}
	We first derive upper bounds for the products $Aa_i$ from
	log-concavity, and then use these bounds to estimate the
	divided derivatives $R_0$ and $R_1$.
	
	\smallskip
	\noindent\emph{Step 1: Bounds for the products $Aa_i$.}
	By concavity of $\log a_j$, interpolation between the
	endpoints $a_1=s$ and $a_c=A$ gives
	\[
	a_j\ge s^{(c-j)/(c-1)}A^{(j-1)/(c-1)}
	\qquad(1\le j\le c).
	\]
	Multiplying these inequalities and applying the
	arithmetic--geometric mean inequality, we obtain
	\[
	(sA)^{c/2}\le\prod_{j=1}^c a_j
	\le\left(\frac{\sum_{j=1}^c a_j}{c}\right)^c
	=D^c.
	\]
	Consequently,
	\[
	sA\le D^2.
	\]
	
	More generally, fix $2\le i\le c$. Interpolating separately
	on the index intervals $[1,i]$ and $[i,c]$, and counting
	their common endpoint only once, gives
	\[
	D^c\ge\prod_{j=1}^c a_j
	\ge s^{i/2}a_i^{(c-1)/2}A^{(c-i+1)/2}.
	\]
	Rearranging and using $A\le D^2/s$, we obtain
	\[
	\begin{aligned}
		(Aa_i)^{c-1}
		&\le D^{2c}s^{-i}A^{i-2}\\
		&\le D^{2(c+i-2)}s^{-2(i-1)}.
	\end{aligned}
	\]
	Taking $(c-1)$st roots yields
	\[
	Aa_i\le D^2
	\left(\frac{D}{s}\right)^{2(i-1)/(c-1)}.
	\]
	The case $i=1$ is precisely the inequality $sA\le D^2$
	proved above.
	
	\smallskip
	\noindent\emph{Step 2: Bounds for the divided derivatives.}
	By Lemma~\ref{lem:two-prime120},
	\[
	A|R_j|
	\le\max_{0\le i\le c-j}
	\left\{\binom{c-i}{j}Aa_i\right\}.
	\]
	Since $D/s\le2$, Step~1 gives, for $i\ge1$,
	\[
	\binom{c-i}{j}Aa_i
	\le D^2\binom{c-i}{j}4^{(i-1)/(c-1)}.
	\]
	
	For $j=0$, the right-hand side is at most $4D^2$.
	The term corresponding to $i=0$ is
	$A\le D^2/s\le4D^2$. Hence
	\[
	A|R_0|\le4D^2.
	\]
	
	For $j=1$, put $x=(i-1)/(c-1)$. Then the terms with
	$i\ge1$ are bounded by
	\[
	(c-1)D^2(1-x)4^x.
	\]
	An elementary maximization gives
	\[
	\max_{0\le x\le1}(1-x)4^x
	=\frac{4}{\mathrm e\log4}<\frac98,
	\]
	where the last inequality follows from
	$\mathrm e>8/3$ and $\log2>2/3$.
	The term corresponding to $i=0$ is bounded by
	\[
	cA\le\frac{cD^2}{s}
	\le\frac{9(c-1)}8D^2,
	\]
	since $s\ge4$ and $c\ge5$. Therefore
	\[
	A|R_1|\le\frac{9(c-1)}8D^2.
	\]
	This proves all the asserted bounds.
\end{proof}

For later use, in the geometric setting put $v=v_2(d)$ and $m=\lfloor(n-c)/2\rfloor$. If $m\ge2c$, then Corollary~\ref{cor:direct124} and \eqref{eq:product121} give
\begin{equation}\label{eq:high-product126}
 A\ge2^{\max(0,c-v)},\qquad s\,2^{\max(0,c-v)}\le D^2.
\end{equation}

\begin{lemma}\label{thm:odd119}
Under \eqref{eq:reduce}, if $4\nmid d$, then $X$ is a numerical complete intersection.
\end{lemma}
\begin{proof}
	We distinguish three cases according to the $2$-adic valuation
	of $d$ and the available trace precision.
	
	\smallskip
	\noindent\emph{Case 1: $d$ is odd.}
	In this case, $M_2^*=n\ge2c$. By
	Corollary~\ref{cor:direct124}, we have $2^j\mid a_j$ for
	$0\le j\le c$. Since all the coefficients are positive,
	\[
	d=\sum_{j=0}^c a_j\ge\sum_{j=0}^c2^j=2^{c+1}-1.
	\]
	As $c\ge3$, Lemma~\ref{lem:index} gives
	\[
	i_X\ge\left(1-\frac1c\right)d+1\ge2^c-1.
	\]
	Thus Theorem~\ref{thm:hilbert55} implies that $X$ is a
	numerical complete intersection.
	
	\smallskip
	\noindent\emph{Case 2: $v_2(d)=1$ and $n\ge4c$.}
	Here $M_2^*=\lfloor n/2\rfloor\ge2c$, so
	Corollary~\ref{cor:direct124} gives
	\[
	2^{j-1}\mid a_j\qquad(1\le j\le c).
	\]
	In particular, $a_c\ge2^{c-1}$. Positivity and log-concavity
	imply that $a_1>1$; otherwise, since $a_0=1$, we would
	have $a_j\le1$ for every $j$, a contradiction.
	
	Using the second interpolation inequality in
	\eqref{eq:interp119}, we obtain
	\[
	a_j\ge
	a_1^{(c-j)/(c-1)}a_c^{(j-1)/(c-1)}
	>2^{j-1}
	\qquad(1\le j<c).
	\]
	Together with $2^{j-1}\mid a_j$, this gives $a_j\ge2^j$
	for $1\le j<c$. Consequently,
	\[
	d\ge1+\sum_{j=1}^{c-1}2^j+2^{c-1}
	=3\cdot2^{c-1}-1.
	\]
	Since $c\ge3$, Lemma~\ref{lem:index} again yields
	\[
	i_X\ge\left(1-\frac1c\right)d+1\ge2^c-1.
	\]
	The conclusion follows from Theorem~\ref{thm:hilbert55}.
	
	\smallskip
	\noindent\emph{Case 3: $v_2(d)=1$ and $n<4c$.}
	Since $d\le n-1$, we have $d\le4c-2$. The genus bound
	in Lemma~\ref{lem:index} therefore gives
	\[
	s\le\left\lceil\frac{d-1}{c}\right\rceil\le4.
	\]
	On the other hand, Lemma~\ref{lem:quadbudget130} gives
	$s\ge4$, so necessarily $s=4$.
	
	The same lemma now yields
	\[
	\begin{aligned}
		q_2
		&\ge\binom{c+1}{2}+2+2c-d\\
		&\ge\binom{c+1}{2}-2c+4\\
		&\ge4,
	\end{aligned}
	\]
	where the last inequality follows from $c\ge3$.
	This contradicts the quadratic rigidity bound
	$q_2\le v_2(d)=1$ in Corollary~\ref{cor:quad130}.
	
	Thus the third case cannot occur, and numerical splitting
	holds in every case with $4\nmid d$.
\end{proof}

\begin{lemma}\label{thm:highc119}
Under \eqref{eq:reduce}, suppose $4\mid d$, the global criteria in Lemma~\ref{lem:finite-reduction} fail, and $c\ge7$. Then $X$ is a numerical complete intersection.
\end{lemma}
\begin{proof}
	We first reduce to codimensions seven and eight, and then
	combine the product estimate, quadratic rigidity and the
	mixed disk criterion to settle the remaining cases.
	
	\smallskip
	\noindent\emph{Step 1: Reduction to $c=7$ or $8$.}
	Write $s=a_1$, $v=v_2(d)$, $A=a_c$ and $D=(d-1)/c$.
	By Lemma~\ref{lem:finite-reduction}, we have $d\le127$,
	$v\le6$, and the bounds \eqref{eq:direct-residual}.
	
	If $s=4$, then $-K_X=(n-3)H$. Since $n\ge3c+3$,
	the hypotheses of \cite[Proposition 2.7]{Park} are satisfied,
	and that result gives $c\le6$, a contradiction.
	Thus $s\ge5$. Combining the quadratic budget with
	\eqref{eq:direct-residual}, we obtain
	\begin{equation}\label{eq:large131}
		d\ge c^2+3c+2-2v,\qquad
		s\ge\frac{d-3c+2}{8}.
	\end{equation}
	Since $d\le127$ and $v\le6$, the first inequality gives
	$c\le10$. Moreover, for $c\ge7$ it gives $d+1\ge5c$,
	and hence
	\[
	m=\left\lfloor\frac{n-c}{2}\right\rfloor\ge2c.
	\]
	We may therefore use the product estimate
	\eqref{eq:high-product126}, namely
	\[
	s\,2^{c-v}\le D^2.
	\]
	
	Suppose that $9\le c\le10$. By \eqref{eq:large131},
	we have $d\ge98$. Since there is no multiple of $32$
	in $[98,127]$, necessarily $v\le4$.
	The second inequality in \eqref{eq:large131} gives
	$s\ge9$. Consequently,
	\[
	288\le s\,2^{c-v}\le D^2
	\le\left(\frac{126}{9}\right)^2<288,
	\]
	a contradiction. Thus only $c=7$ and $c=8$ remain.
	
	\smallskip
	\noindent\emph{Step 2: Reduction to $d\le108$.}
	For $c=7$ or $8$, the coarse mixed disk criterion applies
	whenever $112\le d\le127$. Indeed, the genus bound gives
	\[
	\left\lceil\frac{s}{2}\right\rceil\le9,
	\qquad
	\left\lceil\frac c4\right\rceil\le2.
	\]
	Moreover,
	\[
	d+1\ge8\lceil\sqrt d\rceil+24
	\ge8\lceil\sqrt d\rceil+3c.
	\]
	The first inequality follows by considering
	$112\le d\le121$ and $122\le d\le127$ separately.
	Since $n\ge d+1$, Corollary~\ref{cor:disk} gives
	numerical splitting in this range.
	
	As $4\mid d$, we may therefore assume that $d\le108$.
	
	\smallskip
	\noindent\emph{Step 3: The case $c=7$.}
	The degree bound in \eqref{eq:large131} becomes
	$d\ge72-2v$. Together with $d\le108$ and $v=v_2(d)$,
	this gives the following exhaustive list:
	\[
	\begin{array}{c|l}
		v&\text{Possible values of }d\\\hline
		2&68,76,84,92,100,108\\
		3&72,88,104\\
		4&80\\
		5&96\\
		6&64
	\end{array}
	\]
	
	If $v=2$, then \eqref{eq:large131} and
	\eqref{eq:high-product126} give
	\[
	4(d-19)\le32s\le D^2.
	\]
	However, since $68\le d\le108$, we have
	\[
	D^2=\left(\frac{d-1}{7}\right)^2
	\le\frac{18(d-1)}7<4(d-19),
	\]
	a contradiction.
	
	If $v=3$ and $d=72$, then \eqref{eq:large131} gives
	$s\ge7$, and hence
	\[
	112\le s\,2^{c-v}\le D^2
	=\left(\frac{71}{7}\right)^2<112,
	\]
	again a contradiction.
	
	If $v=6$, then $d=64$. The quadratic budget gives
	\[
	q_2\ge28-\frac{64-16}{2}=4.
	\]
	Thus at least four formal normal degrees are equal to two.
	Moreover, $w\ge8$ and
	\[
	i_X\ge64+2-\left\lceil\frac{63}{7}\right\rceil
	=57>31.
	\]
	Corollary~\ref{cor:repeat131}, applied with $K=4$ and $b=2$,
	therefore gives numerical splitting.
	
	Consequently, the only remaining degrees for $c=7$ are
	\[
	d\in\{80,88,96,104\}.
	\]
	
	\smallskip
	\noindent\emph{Step 4: The case $c=8$.}
	If $v\le3$, then \eqref{eq:large131} gives $d\ge84$.
	Combining its second inequality with
	\eqref{eq:high-product126}, we obtain
	\[
	4(d-22)\le32s\le D^2
	=\left(\frac{d-1}{8}\right)^2<2(d-1).
	\]
	This is impossible for $d\ge84$.
	
	If $v=4$, then $d\ge82$ and $d\equiv16\pmod{32}$,
	which is incompatible with $d\le108$.
	If $v=6$, then $d=64$, whereas \eqref{eq:large131}
	requires $d\ge78$.
	
	Thus necessarily $v=5$ and $d=96$.
	
	\smallskip
	\noindent\emph{Step 5: Applying the refined mixed disk criterion.}
	It remains to consider five pairs $(c,d)$.
	By log-concavity between $a_1=s$ and $a_c=A$, we have
	\[
	a_j\ge\min\{s,A\}\qquad(1\le j\le c).
	\]
	The bounds \eqref{eq:large131} and
	\eqref{eq:high-product126} provide lower bounds for
	$s$ and $A$, and hence a common lower bound $L$ for
	all the coefficients $a_j$ with $j\ge1$.
	
	Recall from \eqref{eq:squares131} that
	\[
	\sum_{j=0}^c a_j^2
	\le U(c,d,L)
	:=1+\bigl(d-1-(c-1)L\bigr)^2+(c-1)L^2.
	\]
	The following table gives, for each remaining pair,
	a suitable lower bound $L$ and an integer radius $R$:
	\[
	\begin{array}{c|r|r|r|r|r}
		c&d&L&U(c,d,L)&R&8R+3c\\\hline
		7&80 &8 &1346&7&77\\
		7&88 &9 &1576&7&77\\
		7&96 &4 &5138&9&93\\
		7&104&11&2096&8&85\\
		8&96 &8 &1970&7&80
	\end{array}
	\]
	In every row, the chosen radius satisfies
	\[
	R^4\ge U(c,d,L),\qquad
	R\ge\max\left\{
	\left\lceil\frac{s}{2}\right\rceil,
	\left\lceil\frac c4\right\rceil
	\right\},
	\]
	where the latter inequalities follow from the genus bound.
	The last column also verifies the dimension requirement
	\[
	8R+3c\le d+1\le n.
	\]
	Thus all hypotheses of the refined mixed disk criterion
	in Corollary~\ref{cor:disk} are satisfied.
	
	It follows that $X$ is a numerical complete intersection
	in each of the remaining cases. This completes the proof
	for all $c\ge7$.
\end{proof}

\begin{lemma}\label{thm:endpoint120}
Under \eqref{eq:reduce}, suppose $4\mid d$ and the global criteria of Lemma~\ref{lem:finite-reduction} fail. If $4\le c\le6$, then $X$ is a numerical complete intersection.
\end{lemma}
\begin{proof}
	We first determine the possible degrees in each codimension,
	and then apply quadratic rigidity and the local divisibility
	estimates to force numerical splitting.
	
	\smallskip
	\noindent\emph{Step 1: Initial degree bounds.}
	Retain the notation of the preceding proof and put
	\[
	u(d)=1+\left\lfloor\frac{d-2}{c}\right\rfloor.
	\]
	By the genus bound and the quadratic budget, we have
	$4\le s\le u(d)$. Comparing the residual bounds
	\[
	c(s-1)+2\le d\le2^c+s-4
	\]
	gives
	\[
	s\le\left\lfloor\frac{2^c+c-6}{c-1}\right\rfloor,
	\qquad
	d\le2^c+\left\lfloor\frac{2^c+c-6}{c-1}\right\rfloor-4.
	\]
	Combining these inequalities with $4\mid d$,
	$d\ge3c+2$ and $d\ge\lceil c^2/2\rceil+2$, we obtain
	the following necessary numerical possibilities:
	\[
	\begin{array}{c|c|l}
		c&\text{Upper bound on }s&\text{Possible values of }d\\\hline
		4&4&16\\
		5&7&20,24,28,32\\
		6&12&20,24,28,32,36,40,44,48,52,56,60,64,68,72
	\end{array}
	\]
	Throughout the proof, we apply Corollary~\ref{cor:repeat131}
	with $b=2$. In every application, the condition
	$2K\le c+s=w$ is satisfied.
	
	\smallskip
	\noindent\emph{Step 2: Codimension four.}
	Here the preceding bounds force $s=4$ and $d=16$.
	By the quadratic budget,
	\[
	q_2\ge\binom{5}{2}+2+8-16=4.
	\]
	Thus Corollary~\ref{cor:quad130} implies that all four
	formal normal degrees are equal to two.
	
	\smallskip
	\noindent\emph{Step 3: Codimension five.}
	If $s\ge5$, then the quadratic budget gives
	\[
	q_2\ge15-\frac{d-12}{2}\ge5,
	\]
	since $d\le32$. Hence all five formal normal degrees
	are equal to two.
	
	Suppose now that $s=4$. We distinguish the remaining
	degrees as follows.
	
	If $d\le24$, the quadratic budget gives
	\[
	q_2\ge27-d\ge3.
	\]
	Three quadratic normal degrees reduce the index threshold
	in \eqref{eq:repeat131} to $9$. Since
	$i_X=n-3\ge d-2\ge18$, numerical splitting follows.
	
	If $d=28$, then $m\ge2c$ and $v=2$.
	The product estimate \eqref{eq:high-product126} gives
	\[
	32\le sA\le D^2=\left(\frac{27}{5}\right)^2<32,
	\]
	a contradiction.
	
	Finally, let $d=32$. Since $3\nmid d$, we have
	$M_3^*=n\ge3c$. By \eqref{eq:deriv3-124},
	\[
	3^5\mid AR_0.
	\]
	On the other hand, $D/s\le2$, so \eqref{eq:weighted121}
	gives
	\[
	A|R_0|\le4D^2
	=4\left(\frac{31}{5}\right)^2<3^5.
	\]
	Therefore $R_0=0$, and at least one formal normal degree
	is equal to two. With $K=1$, the index threshold in
	\eqref{eq:repeat131} is $29$, whereas $i_X\ge30$.
	Thus numerical splitting follows in this case as well.
	
	\smallskip
	\noindent\emph{Step 4: Codimension six with $s=4$.}
	In this case, $-K_X=(n-3)H$. Since $n\ge3c+3$,
	\cite[Proposition 2.7]{Park} applies and gives
	$d\le4c+15=39$. As $4\mid d$, we have $d\le36$.
	
	For $d\le28$, the quadratic budget gives
	\[
	q_2\ge35-d\ge7>c,
	\]
	which is impossible by Corollary~\ref{cor:quad130}.
	
	If $d=32$, then $q_2\ge3$. The repeated-degree criterion
	with $K=3$ applies, since
	\[
	i_X\ge30>25,
	\]
	where $25$ is the threshold in \eqref{eq:repeat131}.
	
	If $d=36$, then $m\ge2c$ and $v=2$. By
	\eqref{eq:high-product126},
	\[
	64\le sA\le D^2=\left(\frac{35}{6}\right)^2<64,
	\]
	a contradiction.
	
	\smallskip
	\noindent\emph{Step 5: Codimension six with $s\ge5$.}
	The quadratic budget gives
	\[
	d\ge56-2v\ge44,
	\]
	since $v\le6$. The value $d=44$ is impossible because
	$v_2(44)=2$, which would require $d\ge52$.
	
	If $d=48$, then
	\[
	q_2\ge21-\frac{48-14}{2}=4.
	\]
	Moreover,
	\[
	i_X\ge48+2-u(48)=42>11.
	\]
	Thus Corollary~\ref{cor:repeat131}, applied with $K=4$,
	gives numerical splitting.
	
	It remains to consider $52\le d\le72$. In this range,
	\[
	m=\left\lfloor\frac{n-c}{2}\right\rfloor
	\ge\left\lfloor\frac{53-6}{2}\right\rfloor
	=23\ge3c.
	\]
	Hence the available local precisions satisfy
	$M_2^*\ge2c$ and $M_3^*\ge3c$. Moreover, $v_3(d)\le2$,
	since $4\mid d$ and $d\le72$.
	
	The residual degree bound $d\le8s+3c-2$ gives
	\[
	\frac{D}{s}
	\le\frac8c+\frac{3c-3}{cs}
	\le\frac86+\frac{15}{24}
	=\frac{47}{24}<2.
	\]
	Thus the estimates in \eqref{eq:weighted121} apply.
	Put
	\[
	W=3^{v_3(d)}D^2<9(72/6)^2=1296.
	\]
	
	We now show that $R_0=R_1=0$. By the simultaneous
	divisibility \eqref{eq:combined121}, we have
	\[
	6^{6-j}\mid 3^{v_3(d)}AR_j
	\qquad(j=0,1).
	\]
	However, the bounds in \eqref{eq:weighted121} give
	\[
	\begin{aligned}
		3^{v_3(d)}A|R_0|
		&\le4W<6^6,\\
		3^{v_3(d)}A|R_1|
		&\le\frac{45}{8}W<7290<6^5.
	\end{aligned}
	\]
	These inequalities and the preceding divisibilities force
	$R_0=R_1=0$.
	
	Since $R_0=R(1)$ and $R_1=R'(1)$, the polynomial $R(z)$
	is divisible by $(z-1)^2$. Equivalently, at least two
	formal normal degrees are equal to two.
	
	For $K=2$, the index threshold in \eqref{eq:repeat131}
	is $43$. On the other hand, since $d+2-u(d)$ is
	nondecreasing, we have
	\[
	i_X\ge d+2-u(d)\ge54-u(52)=45>43.
	\]
	Therefore Corollary~\ref{cor:repeat131} gives numerical
	splitting in the remaining interval.
	
	This exhausts all possibilities in codimensions four,
	five and six, and completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:small}]
	By the hypotheses and Lemma~\ref{lem:reduce}, we have
	$n\ge3c+3$, and $X$ is Fano.
	
	If any of the global splitting criteria considered in
	Lemma~\ref{lem:finite-reduction} applies, then $X$ is a
	numerical complete intersection. We may therefore assume
	that all these criteria fail, so that the residual bounds
	\eqref{eq:direct-residual} hold.
	
	If $4\nmid d$, the conclusion follows from
	Lemma~\ref{thm:odd119}. Hence it remains to consider
	$4\mid d$. We distinguish three ranges of codimension:
	
	\begin{itemize}
		\item If $c=3$, then Lemma~\ref{lem:index} gives
		\[
		i_X\ge\left(1-\frac1c\right)d+1\ge7=2^c-1.
		\]
		Thus Theorem~\ref{thm:hilbert55} applies.
		
		\item If $4\le c\le6$, the conclusion follows from
		Lemma~\ref{thm:endpoint120}.
		
		\item If $c\ge7$, the conclusion follows from
		Lemma~\ref{thm:highc119}.
	\end{itemize}
	
	These cases exhaust all the remaining numerical possibilities.
	Therefore $X$ is a numerical complete intersection throughout
	the stated range.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
	Suppose, to the contrary, that $X$ is neither a complete
	intersection nor projectively equivalent to the indicated
	Grassmannian. By Lemma~\ref{lem:reduce}, $X$ satisfies
	the numerical conditions \eqref{eq:reduce}.
	
	Theorem~\ref{prop:small} therefore implies that $X$ is
	a numerical complete intersection of type
	$2\le b_1\le\cdots\le b_c$, with
	\[
	d=\prod_{i=1}^c b_i.
	\]
	Since $x+y\le xy$ for integers $x,y\ge2$, induction gives
	\[
	\sum_{i=1}^c b_i\le\prod_{i=1}^c b_i=d\le n-1.
	\]
	In particular, the sufficient condition
	\eqref{eq:sum54} of Theorem~\ref{thm:full-extraction54}
	is satisfied.
	
	In fact, at the start of every degree block, we have
	\[
	\begin{aligned}
		L+rb
		&=\sum_{i=1}^k(b_i-1)+(c-k)b_{k+1}\\
		&\le\sum_{i=1}^c b_i-k\\
		&\le d-k\le n-1.
	\end{aligned}
	\]
	Thus only the strict-budget case
	\eqref{eq:strict-budget123} is needed for the present
	application.
	
	Applying Theorem~\ref{thm:full-extraction54}, we obtain
	homogeneous forms of degrees $b_1,\ldots,b_c$ forming
	a regular sequence whose common zero scheme is precisely
	$X$. Hence $X$ is a scheme-theoretic complete intersection,
	contrary to our assumption.
\end{proof}

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\end{document}